\documentclass[11pt,a4paper]{article}
\usepackage[margin=23.5mm,top=24mm,bottom=24mm,headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,tabularx,array,enumitem,needspace}
\usepackage{mathrsfs}
\usepackage{graphicx,xcolor,tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage{fancyhdr,titlesec}
\definecolor{deep}{HTML}{16364C}
\definecolor{sea}{HTML}{006562}
\definecolor{mute}{HTML}{465E6B}
\definecolor{rust}{HTML}{994128}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,pdfencoding=auto,
 pdftitle={Certifying a Direction from Noisy Spectral Radii of a Time-One Map},
 pdfauthor={Rui Hao},pdfsubject={Computer-assisted proof for a 262-dimensional feedback system.}]{hyperref}
\usepackage{bookmark}
\usepackage[font=small,labelfont=bf,labelsep=period,justification=centering]{caption}
\fancypagestyle{opening}{\fancyhf{}
 \fancyfoot[L]{\sffamily\footnotesize\color{mute}28 December 2026}
 \fancyfoot[R]{\sffamily\bfseries\color{deep}\thepage}}
\titleformat{\section}{\Large\sffamily\bfseries\color{deep}}{\thesection}{.7em}{}
\titleformat{\subsection}{\large\sffamily\bfseries\color{sea}}{\thesubsection}{.6em}{}
\titlespacing*{\section}{0pt}{2.8ex plus 1ex minus .5ex}{1.15ex}
\titlespacing*{\subsection}{0pt}{2.2ex plus .7ex minus .5ex}{.7ex}
\newtheoremstyle{main}{9pt}{9pt}{\normalfont}{}{\color{deep}\bfseries}{.}{.55em}{}
\theoremstyle{main}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{checkpt}{Certificate}
\newcommand{\given}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\R}{\mathbb R}
\newcommand{\Nrm}{\mathcal U}
\newcommand{\dif}{\mathrm d}
\newcommand{\jj}{\mathcal J}
\newcommand{\eps}{\varepsilon}
\newcommand{\ee}{\mathrm e}
\newcommand{\Gt}{\widehat G}
\newcommand{\ph}{\widehat\phi}
\newcommand{\PP}{\mathcal P}

\newcommand{\comp}{\mathcal C}
\newcommand{\src}{\mathcal S}
\newcommand{\BP}{B_{\mathrm g}}
\newcommand{\Xg}{X_{\mathrm g}}
\newcommand{\Na}{N_{\mathrm{act}}}
\newcommand{\omhat}{\widehat\Omega}
\newcommand{\gh}{\widehat g}
\newcommand{\ddh}{\widehat d}
\newcommand{\sg}{\operatorname{sgn}}

\newcommand{\adj}{\operatorname{adj}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\spec}{\operatorname{spec}}
\newcommand{\spann}{\operatorname{span}}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\pr}[1]{P_{#1^\perp}}

\newcommand{\bmat}[1]{\begin{pmatrix}#1\end{pmatrix}}
\newcommand{\td}[1]{\times10^{#1}}
\newcommand{\secref}[1]{Section~\ref{#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi.org/#1}}
\setlist{itemsep=2pt,topsep=4pt,leftmargin=1.7em}
\allowdisplaybreaks[1]
\begin{document}
\thispagestyle{opening}
\pdfbookmark[1]{Certifying a Direction from Noisy Spectral Radii of a Time-One Map}{title}
{\raggedright\noindent\sffamily\bfseries\color{deep}\fontsize{23}{27}\selectfont
Certifying a Direction from\\[2pt]Noisy Spectral Radii of a Time-One Map\par}
\vspace{9pt}
{\noindent\large Rui Hao\par}
\vspace{8pt}
{\color{sea}\hrule height .7pt}
\vspace{9pt}
\noindent\textbf{Abstract.}\enspace
At one fixed position in a smooth 262-dimensional feedback system, a probe sets the initial memory and returns the spectral radius of the derivative of the time-one map. We give a deterministic procedure that estimates a unit vector in $\R^{88}$ within Euclidean distance $1/10$ of the value of \emph{every} fixed compatible jet with a tangent derivative of rank at most two and norm at most two. The procedure uses at most 499 probes with arbitrarily correlated absolute errors up to $10^{-10}$. The guarantee of success assumes a source near a specified two-axis family, with both axes unknown and one fixed operator perturbation of norm at most $10^{-6}$. A standalone 28-probe test bounds two projections by excluding intervals of possible values. A 471-probe construction supplies a frame that passes the test throughout the source family. The proof allows repeated roots, changes of dominant root and rotation of the range. Integer interval computations and polynomial infeasibility certificates establish the uniform bounds.

\section{Two guarantees for one observation problem}\label{intro}
The same spectral radius can arise from a positive real eigenvalue or from a nonreal conjugate pair in a reduced matrix. At a repeated eigenvalue even an arbitrarily small change in a derivative can produce a square-root change in a reading. These effects complicate the extraction of a direction from one scalar per experiment. We separate the construction of a proposed direction from the proof of its accuracy.

The test uses a proposed orthonormal pair $(a,h)$. On a line of initial memories $q(a-ch)$, the unknown direction $u'$ enters a scalar denominator through $(a-ch)^\top u'$. Eight coefficients absorb the other unknowns on that line. A finite set of readings rules out an entire interval of this projection. Two slopes give complementary bounds, and eliminating $h^\top u'$ certifies $a$. This part works for a broad class of competitors even if another procedure supplied the frame.

Producing a frame is a different problem. Our first differences recover a mixture of the target and an unknown axis. We steer this mixture on a short arc, estimate two tangential derivatives by regular simplices, and correct the resulting frame within a space of dimension at most three. The construction uses the same physical coordinates at every step. The only observations are noisy radii.

\subsection{The source and the compatible set}
Let $V$ be the real reduced regular representation of $C_5$. Write $F=\mathbf1^{\oplus84}\oplus V$, $A_n=F\oplus V^{\oplus n}$, and $Z_n=S(A_n)$ for the unit sphere of $A_n$. Thus $F$ has dimension 88 and $A_{21}$ has dimension 172. Write $J_n:F\hookrightarrow A_n$ for the first-block isometry, $J=J_{21}$, and fix a known unit vector $p$ in the trivial subspace of $F$. Put $P=I-pp^\top$. A smooth equivariant angular map $f:Z_{20}\to S(F)$ has the following data at a fixed $\xi\in Z_{20}$.
\begin{equation}\label{jet}
 u=f(\xi),\qquad A=\dif f_\xi (I-\xi\xi^\top)J_{20}.
\end{equation}
We call $(u,A)$ a jet, retaining only the indicated part of the derivative. Vector norms are Euclidean and matrix norms are induced unless specified.

A probe labelled by $w\in F$, $\norm w<4$, starts the system of \secref{model} at clock $-1$, position $y=(\xi,0)$ and memory $(w,0)$. It returns a scalar $\widetilde R$ within $10^{-10}$ of
\[
 R_{u,A}(w)=\rho\big(D\PP(-1,y,(w,0))\big),
\]
where $\PP$ is the time-one map. Each probe resets the initial state. Errors may depend on the entire history. The position, clock and last memory coordinate are exact. We distinguish the issued label $w$ from its ideal value when implementing a probe.

The class of competitors is
\begin{equation}\label{comp}
 \comp=\{(u',A'):\ \norm{u'}=1,\ {u'}^\top A'=0,\ \rank A'\le2,\ \norm{A'}\le2\}.
\end{equation}
Given the actual sequence $(w_k,\widetilde R_k)$, a \emph{single} pair in $\comp$ is compatible if
$\abs{R_{u',A'}(w_k)-\widetilde R_k}\le10^{-10}$ for every $k$. The formula of \secref{model} defines this radius even for algebraic pairs for which no global realization has been specified. This enlargement only strengthens the accuracy claim.

For guaranteed success the true pair belongs to the subclass $\src\subset\comp$. There exist orthonormal $e_0,b_0\in p^\perp\cap u^\perp$ such that
\begin{equation}\label{source}
 \begin{aligned}
 A_0&=e_0(e_0+\gamma_0 b_0+\tau p)^\top+b_0b_0^\top,&
 |\gamma_0|&\le1,\qquad .5\le|\tau|\le.54,\\
 A&=A_0+\Delta A,&\norm{\Delta A}&\le\sigma=10^{-6}.
 \end{aligned}
\end{equation}
There is no restriction on $p^\top u$. The perturbation is fixed across the experiment and may rotate the range. The decoder knows the physical basis, $p$ and the stated bounds. It receives none of $u,A,e_0,b_0,\gamma_0,\tau$. For analysis alone orient $e=\sg(\tau)e_0$ and choose the sign of $b=\pm b_0$ so that
\begin{equation}\label{orientation}
 A_0=e(e+\gamma b+\ell p/2)^\top+bb^\top,\qquad
 \ell=2|\tau|\in[1,1.08],\qquad \gamma=|\gamma_0|\in[0,1].
\end{equation}
Either sign of $b$ works at zero shear.

\subsection{Three results}
\begin{theorem}[A posteriori certification with 28 probes]\label{thpost}
Given any orthonormal pair $a,h\in F$, apply the two-line test of \secref{post}. If the test accepts, every pair $(u',A')\in\comp$ compatible with its 28 readings satisfies $\norm{a-u'}<1/10$. The test needs no assumption on the construction of $a,h$ or on membership in $\src$.
\end{theorem}

\begin{theorem}[A proposal with at most 471 probes]\label{thprop}
For every fixed source in $\src$ and every admissible error sequence, the procedure of \secref{procedure} terminates and returns an orthonormal pair $(a,h)$ satisfying
\begin{equation*}\tag{I}\label{I}
 \begin{gathered}
 \norm{a-u}\le .008,\qquad |u^\top h|\le13\sigma,\qquad e^\top h\ge.947,\\
 |\gamma b^\top a|\le12\sigma,\qquad |\gamma b^\top h|\le8\sigma .
 \end{gathered}
\end{equation*}
Every such frame passes the 28-probe test under every admissible continuation of the errors. The decoder never needs to evaluate \eqref{I}.
\end{theorem}

\begin{theorem}[Direction recovery with at most 499 probes]\label{thtotal}
In the experiment above, a deterministic decoder returns a unit vector $a$ with $\norm{a-u'}<1/10$ simultaneously for all fixed competitors in $\comp$ compatible with the complete record. The guarantee of termination and acceptance holds on $\src$. Every issued label has norm less than 4 and every last memory coordinate is zero.
\end{theorem}

\begin{proof}[Deduction of Theorem~\ref{thtotal}]
Theorem~\ref{thprop} produces an accepted frame. Compatibility with the full record implies compatibility with the final 28 readings, so Theorem~\ref{thpost} applies. The call counts add even if no repeated label is reused.
\end{proof}

\begin{table}[ht]
\centering
\caption{Maximum numbers of scalar readings. A simplex includes no separate centre reading.}\label{budget}
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}llr@{}}
\toprule
Operation & Measurements & Calls\\
\midrule
Initial direction & Opposite labels on 88 fixed axes &176\\
Side selection & One pair and at most one extra label &3\\
Steering & One simplex and at most nine pairs &106\\
Frame & Two simplices &176\\
Correction & At most four pairs and one angular pair &10\\
\midrule
Proposal & &471\\
A posteriori test & Two lines with 14 labels each &28\\
\midrule
Total & &499\\
\bottomrule
\end{tabular*}
\end{table}

The source restriction matters. Constant maps $p$ and $-p$ with $A=0$ both yield $R=1$ for all the permitted probes. No single estimate has the stated accuracy on both. Supplying $e_0$ to the decoder would change the experiment. The counts in Table~\ref{budget} are upper bounds for the case in which both axes are unknown.

\subsection{Relation to existing results and organization}
For nonnegative matrices $K$, Delmas, Dronnier and Zitt~\cite{ddz} prove that equality of $\rho(K\operatorname{diag}\alpha)$ for all binary vectors $\alpha$ is equivalent to equality of all corresponding principal minors. Our experiment varies a signed feedback derivative and seeks one vector under bounded errors. Non-Lipschitz behaviour of spectral functions at defective matrices is a general obstruction discussed by Burke and Overton~\cite{bo}. In our setting a quadratic reduction permits explicit estimates even at a coalescence. We use the regular simplex gradient identity without a centre evaluation, as in Coope and Tappenden~\cite{ct}. Excluding candidate projections under deterministic error bounds is related to set inversion~\cite{jw}. Neumaier and Shcherbina~\cite{ns} use interval arithmetic and directed rounding to validate bounds in linear optimization. We separate numerical search from verification by checking nonnegative polynomial weights on whole intervals.

Section~\ref{model} derives the observation and its finite-precision error. Section~\ref{post} proves Theorem~\ref{thpost}. Section~\ref{bands} constructs the numerical bands used by the test and proves that \eqref{I} suffices for acceptance. Sections~\ref{procedure}--\ref{finish} construct and justify the proposal. Section~\ref{evidence} describes the executable certificates and the distinction between uniform proof and numerical diagnostics.

\section{The physical system and the observed scalar}\label{model}
\subsection{Integration on the clock section}
Use the state $(s,y,m)\in\R\oplus A_{21}\oplus(F\oplus\R)$, of dimension $1+172+89=262$. For $m=(m_F,m_\circ)$ define
\[
 \Phi(m)=\frac{P m_F}{\sqrt{1+\norm m^2}}+
                 p\frac{\norm m^2}{1+\norm m^2}.
\]
Both denominators use the full memory. The component along $p$ is strictly positive for every nonzero memory.

Write $y=(x,\zeta)$, $x\in A_{20}$, $\zeta\in V$, and $r=\norm x$. For a fixed smooth equivariant baseline $f_0:Z_{20}\to S(F)$ use its given smooth equivariant filling $U_0$ with $U_0(x)=f_0(x/r)$ for $r\ge1/2$ and $U_0=p$ near zero. Set
\[
 \begin{aligned}
 \chi(r)&=\frac{l(r-1/2)}{l(r-1/2)+l(1-r)},&
 l(t)&=\begin{cases}\exp(-1/t)&t>0,\\0&t\le0,\end{cases}\\
 \psi(y)&=\frac{\norm y^2-1}{1+\norm y^2},&
 B(y)&=(U_0(x)-\chi(r)f_0(x/r),\psi(y)),\\
 D_f(y)&=(\chi(r)f(x/r),0),&
 H_f(y)&=B(y)+D_f(y).
 \end{aligned}
\]
Extend the cut-off angular terms by zero at $r=0$. The baseline and its filling are fixed. At $y=(\xi,0)$ the value and first derivative of $H_f$ depend only on the angular write and $\psi$.

The smooth one-periodic clock profile $h_{\rm cl}$ equals $-1$ on $[0,.28]\cup[.72,1]$ and $1$ on $[.40,.60]$, with strictly monotone transitions. Smooth bounded gates $\sigma_\pm$ are one near $\pm1$, respectively, are supported in $\{\pm s\ge1/4\}$ and have bounded derivatives. The nonnegative smooth unit-integral pulses $\mu_0,\mu_1,\mu_2$ are supported inside $(.05,.10),(.45,.55),(.80,.90)$, respectively. Let $\lambda_0$ be the difference of two such pulses supported inside $(.13,.17)$ and $(.19,.23)$ in that order. All pulses repeat with period one. The equations are
\begin{equation}\label{pulses}
 \begin{aligned}
 \dot s&=h'_{\rm cl}(t)+h_{\rm cl}(t)-s,\\
 \dot y&=(\lambda_0(t)+\mu_2(t))\sigma_-(s)J\Phi(m),\\
 \dot m&=\mu_0(t)\sigma_-(s)B(y)+\mu_1(t)\sigma_+(s)D_f(y).
 \end{aligned}
\end{equation}
The vector field is smooth and equivariant. Bounded derivatives in the state variables give global existence and uniqueness. With $s(0)=h_{\rm cl}(0)$ the active gates are flat at one. The first write adds $B(y)$ to $m$. While $m$ stays fixed, the positive and negative displacements undo each other exactly. The second write adds $D_f(y)$, after which the final displacement is $J\Phi(m+H_f(y))$. Thus
\begin{equation}\label{return}
 m^+=m+H_f(y),\qquad y^+=y+J\Phi(m^+).
\end{equation}
This is the time-one map on the clock section for arbitrary initial memory. We impose no return of the initial point to itself.

\subsection{Reduction of the characteristic polynomial}
At a probe let $r_0=w+u$, $D=1+\norm{r_0}^2$ and $z=D^{-1/2}$. Since $\chi(1)=1$ and $\chi'(1)=0$, $m^+=(r_0,0)$. Define $B_1=DH_f(y)$, $Q_1=J D\Phi(m^+)=J[E,0]$, where
\begin{equation}\label{Emat}
 E=zP+(-z^3Pr_0+2z^4p)r_0^\top.
\end{equation}
The last row of $B_1$ is $y^\top$, and the first 88 rows of $B_1J$ give $A$. The last column of $Q_1$ vanishes here because the final scalar memory is zero. Including the independent clock variation yields
\[
 D\PP=\ee^{-1}\oplus
 \bmat{I+Q_1 B_1&Q_1\\ B_1&I}.
\]
For $\lambda\ne1$ the Schur complement in the lower right block gives the factor
$(\lambda-1)^{89-172}\det((\lambda-1)^2I_{172}-\lambda Q_1B_1)$.
Exchanging the rectangular factors through the 88-dimensional first block contributes $(\lambda-1)^{2(172-88)}$. Polynomial identity extends the result to every $\lambda$,
\begin{equation}\label{char}
 \det(\lambda I-D\PP)
 =(\lambda-\ee^{-1})(\lambda-1)^{85}
 \det\big((\lambda-1)^2I_{88}-\lambda EA\big).
\end{equation}
In particular the exponent 85 is present before any further unit roots from the reduced determinant.

\begin{lemma}[Observable transform]\label{scalar}
For $R=R_{u,A}(w)$ set $G=R+R^{-1}-2$. Then
\begin{equation}\label{G}
 G=\max_{\mu\in\spec(EA)}g(\mu),\qquad
 g(\mu)=\frac{|\mu|+|\mu+4|-4}{2}.
\end{equation}
The function $g$ is 1-Lipschitz on $\mathbb C$. For pairs in $\comp$ all real negative $\mu$ contribute zero.
\end{lemma}
\begin{proof}
Equation~\eqref{char} pairs reciprocal multipliers with $\mu=(\lambda-1)^2/\lambda$ and $\mu+4=(\lambda+1)^2/\lambda$. The two distances in \eqref{G} sum to $2(|\lambda|+|\lambda|^{-1})$. Taking the larger modulus in each pair gives the formula, since $R\ge1$. The triangle inequality proves the Lipschitz bound. Orthogonality of the two components in $\sqrt D E=P(I-r_0r_0^\top/D)+2z^3p r_0^\top$ gives
\begin{equation}\label{Ebound}
 \norm{\sqrt D E}^2\le1+\frac{(4-D-D^2)_+(D-1)}{D^3}\le (9/8)^2 .
\end{equation}
Here $x_+=\max(x,0)$. On the positive part the second inequality reduces to
$17-77x+243x^2+81x^3\ge0$, $x=D-1\ge0$. The quadratic alone is positive. For $D\ge1.562$ the first bound is one. Thus $|\mu|\le9/4$ and $g$ vanishes on the relevant negative axis.
\end{proof}

\subsection{Three sources of error}\label{error}
An issued label may differ from its ideal label by at most $\delta=10^{-24}$ in norm. To bound its effect for \emph{every} competitor, factor $A'=U'W'$ using two orthonormal columns in $(u')^\perp$ spanning a space containing the range, padding with a zero coefficient row if necessary. Compare the two matrices $W'E U'$ of order two. In a unit direction, with $r=\norm{r_0}$, differentiation gives
\[
 \norm{E'}\le 3rz^3+3r^3z^5+8r^2z^6+2z^4\le7 .
\]
Use $rz^3\le1/2$ and $r^2z^4\le1/4$. The compressed matrices differ by at most $14\delta$. At a root of one, the singular values of the other characteristic matrix are bounded by $14\delta$ and $9/2$, respectively. Its determinant bounds the product of the distances to its roots. Interchanging the two matrices gives spectral set distance at most $\sqrt{63\delta}$. Zero roots in the full matrix only add the baseline. By \eqref{G} the change of $G$ is at most $8\sqrt\delta$, including at a Jordan block.

First approximate an arbitrary reported real radius by a rational within $10^{-12}$ if needed, clip below at one, then transform by $R+R^{-1}-2$ and round to the nearest multiple of $10^{-12}$. Denote the result by $\Gt$. The transform on $[1,\infty)$ has derivative in $[0,1]$. In units of $10^{-12}$ the total allowance is $100+1+8+.5<110$, so at the ideal label we have
\begin{equation}\label{eta}
 |\Gt-G|\le\eta=1.1\td{-10},\qquad
 \ph=\frac{1}{2\Gt^2},\qquad \phi=\frac{1}{2G^2}.
\end{equation}
We use the reciprocals only on regions certified to have $G>\eta$. The operator perturbation in \eqref{source} remains in the exact map throughout. It has no share in the budget \eqref{eta}.

\section{A certificate from two lines}\label{post}
\subsection{The test}
Fix $a,h$ with $\norm a=\norm h=1$ and $a^\top h=0$. On each line $v=a-ch$, issue $w=qv$ for the following integers $1000q$.
\[
\begin{array}{c@{\quad}rrrrrrr}
\toprule
 c&\multicolumn{7}{c}{1000q\text{ in two rows per slope}}\\
\midrule
 .7 &-3261&-2007&-1393&-1065&-819&-631&-451\\
    &-251&-115&61&254&721&1516&3261\\[2pt]
 2.8&-1339&-876&-572&-336&-259&-185&-71\\
    &-47&-25&25&104&296&622&1339\\
\bottomrule
\end{array}
\]
All ideal norms are below 3.99. Let $Q_c$ be the 14 values on line $c$. The table \code{probes.txt} contains rational intervals $[L_{cqj},U_{cqj}]$ defined by the explicit rounding rules of \secref{bands}. Accept precisely when
\begin{equation}\label{test}
 \forall c\in\{.7,2.8\}\quad\exists j\in\{0,\ldots,10\}\quad
 \forall q\in Q_c\qquad
 L_{cqj}+\eta\le\Gt_{cq}\le U_{cqj}-\eta .
\end{equation}
A line must use the same bin $j$ for every one of its readings. The two lines may use different bins. The comparisons for 11 bins reuse the same data. Equation~\eqref{eta} then puts each compatible jet's ideal $G$ in the selected band. We first prove the implication of this table for arbitrary compatible jets. Its source-side construction will enter only later.

\subsection{Eight shared coefficients per line}
Set $d=a^\top u'$, $r_h=h^\top u'$ and $d_c=d-cr_h$. On a given line
\[
 D=2+2qd_c+(1+c^2)q^2 .
\]
Use the factorization of \secref{error} and put $C=W'PU'$, $B'=U'\adj(C)W'$. The nonzero eigenvalues of $EA'$ and $M=W'EU'$ coincide. Since $(u')^\top U'=0$, the rank-one determinant identity in dimension two gives
\begin{equation}\label{TH}
 \begin{aligned}
 T=\tr M&=D^{-3/2}P_2(q)+D^{-2}\lambda q,&\lambda&=2v^\top A'p,\\
 H=\det M&=D^{-2}H_2(q)+D^{-5/2}\nu q,&\nu&=2v^\top B'p,\\
 P_2(q)&=D\tr C-qv^\top A'P(u'+qv),\\
 H_2(q)&=D\det C-qv^\top B'P(u'+qv).
 \end{aligned}
\end{equation}
These identities also hold for singular $C$. Form $\theta\in\R^8$ from the three ascending coefficients of $P_2$, then $\lambda$, the three ascending coefficients of $H_2$, then $\nu$. Since $\norm{\adj(C)}=\norm C\le2$ and $\norm{B'}\le4$, the respective absolute bounds are
\[
 8,\quad10\norm v,\quad6\norm v^2,\quad4\norm v,\qquad
 8,\quad12\norm v,\quad8\norm v^2,\quad8\norm v .
\]
We enlarge these to $\norm\theta_\infty\le256$ and allow separate coefficients on different lines. Within one line the 14 rows retain the same $d_c,\theta$. Changing the jet between queries would invalidate this step.

\subsection{Linear constraints for the actual dominant root}
Fix a closed trial interval $[\alpha,\beta]$ for $d_c$ and a row with band $[L,U]$. Use
\[
 D_*=\max(1,2+2\min(q\alpha,q\beta)+(1+c^2)q^2),\qquad
 N=\frac{\lceil 1000m/\sqrt{D_*}\rceil}{1000},\quad
 m=\begin{cases}2&D_*\ge1.562,\\9/4&D_*<1.562.\end{cases}
\]
By \eqref{Ebound}, $N\le9/4$ bounds both root moduli. The table satisfies $0<L<U$ and $L(L+4)>2U$ in every row.

\begin{lemma}\label{common}
Write
\[
 T_*=\max\big(-2N,\min(L-N,L(L+4)-(L+2)N)\big),\qquad
 \Psi(g,T)=\left(g+\frac{2g-T}{g+2}\right)^2 .
\]
Every compatible row satisfies
\begin{equation}\label{commonbounds}
 T_*\le T\le2U,\qquad UT-U^2\le H\le\min\{N^2,\Psi(U,T)\}.
\end{equation}
For real roots one can add $T\ge L-N$ and $H\le LT-L^2+(U-L)^2$. For a conjugate pair one can add $H\ge\Psi(L,T)$.
\end{lemma}
\begin{proof}
With real roots and $G\ge L>0$, the larger root is $G$, including at a double positive root. Then $T\le2G$, $H=GT-G^2$ and $T\ge G-N$. The lower bound follows from $(G-U)(T-G-U)\ge0$. The real upper bounds follow from $H\le G^2$ and $(G-L)(T-G-L)\le(G-L)^2$.

For a nonreal pair, $|\mu|=\sqrt H$ and $|\mu+4|=\sqrt{H+4T+16}$. Equation~\eqref{G} implies
\[
 \sqrt H=G+\frac{2G-T}{G+2},\qquad T\le2G.
\]
The inequality follows also from $g(\mu)\ge\Re\mu$. The bound $\sqrt H\le N$ gives $T\ge G(G+4)-(G+2)N$, increasing in $G\ge L$. We have $H\ge G^2\ge UT-U^2$. For $g\in[L,U]$ and $-2N\le T\le2U$, both $g+2-(T+4)/(g+2)$ and its derivative in $g$ are positive. The first assertion uses $L(L+4)>2U$, the second $N\le9/4$. Thus $\Psi$ increases in $g$. This proves the remaining bounds.
\end{proof}

Subdivide $S=2U-T$ within $[0,2U-T_*]$. On $x\le S\le y$ the inequality $S^2\le(x+y)S-xy$ gives the common linear constraint
\[
 H+wT\le U^2+2Uw-xy/(U+2)^2,\qquad
 w=2U/(U+2)+(x+y)/(U+2)^2 .
\]
On a conjugate branch use three supporting lines of the convex quadratic,
\[
 H\ge L^2+b(2L-T)-s^2/(L+2)^2,\quad
 b=\frac{2L}{L+2}+\frac{2s}{(L+2)^2},\qquad
 s\in\{0,.33,.7\}(2L-T_*) .
\]
The tree may choose different branches at different labels. This freedom includes changes of root type and of the maximizing root.

\subsection{Integer exclusion on closed intervals}
Each inequality is of the form $\alpha T+\beta H\le k$ for rational $\alpha,\beta,k$. Write the current projection interval as $d_c=m_0+h_0x$, $|x|\le1$, and $D=D_m(1+\omega x)$ with $D_m=D(m_0)$, $\omega=2qh_0/D_m$. Multiplication by $(D/D_m)^2$ turns the inequality into $\mathcal A(x)\theta\le b(x)$. For $L_q=(1,q,q^2)$ the four blocks of the row and its right side are
\[
 \begin{aligned}
 \mathcal A(x)&=\left(\alpha D_m^{-3/2}\sqrt{1+\omega x}\,L_q,\ 
              \alpha q D_m^{-2},\
              \beta D_m^{-2}L_q,\
              \frac{\beta q D_m^{-5/2}}{\sqrt{1+\omega x}}\right),\\
 b(x)&=k(1+\omega x)^2 .
 \end{aligned}
\]
Constant additional rows are $\theta_i\le256$ and $-\sum_i\theta_i/8\le256$.

The file \code{proof.txt.gz} records 22 trees in preorder. A node bisects $d_c$, splits a row between real and conjugate roots, or subdivides the interval of $S$ for a row and adds the corresponding secant and side constraint. The verifier follows both children, including their common boundary. It maintains the valid rows separately on each branch. Each leaf selects nine valid rows and one polynomial of degree at most four per row. Its constant coefficient is at least the sum of the absolute values of its other coefficients. Thus every weight is nonnegative throughout $[-1,1]$.

For clarity, the primary verification in \code{verify.py} uses scale $10^{22}$ for the rows. It checks $D_m>0$ and $|\omega|<1$ and truncates the binomial expansions of the two half powers after order four. Scaled coefficients involving square roots are truncated towards zero by integer square root. If $v_4$ is the scaled fourth term's coefficient, a bound in the same units for the tail is
\[
 \left\lceil (|v_4|+1)\frac{|\omega|}{1-|\omega|}\right\rceil.
\]
Successive absolute terms in the tail have ratio at most $|\omega|$. Multiplication by each rational row factor is rounded down. For $n$ stored coefficients, factor $f$ and tail bound $t$, the error allowance $n+\lceil |f|(n+t)\rceil$ covers both rounding stages. Convolve with the weights scaled by $10^{14}$, multiplying each error bound by the sum of the absolute weight coefficients.

Let $C_{ij}$ be the resulting integer coefficient of degree $j$ in column $i$, with column zero the right side, and $e_i$ the total column error. Every leaf passes
\begin{equation}\label{gap}
 -C_{00}-\sum_{j=1}^{8}|C_{0j}|-e_0>
 256\sum_{i=1}^{8}\left(e_i+\sum_{j=0}^{8}|C_{ij}|\right).
\end{equation}
This puts the largest possible right side strictly below the smallest possible left side for $\norm\theta_\infty\le256$. A nonnegative combination of valid inequalities cannot have this property at a feasible point.

\begin{checkpt}[The two exclusions]\label{treecheck}
For each of the 11 bins on each line the indicated closed interval contains no feasible projection. The counts below sum over bins. The margins are lower bounds for the weighted contradiction, in rescaled units.
\[
\begin{array}{crrrrrr}
\toprule
 c&\text{Excluded interval}&\text{Bisections}&\text{Root splits}&\text{Secants}&\text{Leaves}&\text{Margin}\\
\midrule
 .7&[-1.221,.99725]&25\,447&14\,839&2\,546&42\,843&1.43\td{-9}\\
 2.8&[1.004,2.974]&33\,358&43\,116&29\,149&105\,634&1.33\td{-10}\\
\bottomrule
\end{array}
\]
\end{checkpt}
The primary run verifies the generated table, tree syntax, active rows, both children of every split, \eqref{gap} and exact exhaustion of the stream. The separate \code{independent\_tree.py} check includes row factors before taking integer square roots at scale $10^{41}$, expands to order seven and keeps all eleven orders after convolution as well as the constant term. Its respective margins exceed $1.4314\td{-9}$ and $1.3363\td{-10}$ after division by $10^{55}$. These margins serve only to prove infeasibility. The reading tolerance has already been charged in \eqref{test}.

\begin{proof}[Proof of Theorem~\ref{thpost}]
The outer endpoints lie beyond the applicable bounds $|d_c|\le\sqrt{1+c^2}$. By Certificate~\ref{treecheck}, every compatible pair satisfies
\[
 d-.7r_h>.99725,\qquad d-2.8r_h<1.004 .
\]
Four times the first lower bound minus the second upper bound gives $3d>2.985$. Thus $d>.995$ and $\norm{a-u'}^2=2(1-d)<.01$. The strict inequalities follow from excluding closed intervals, as shown in Figure~\ref{triangle}. Only the frame and the 28 readings enter this deduction.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.05cm,y=.61cm,>=Stealth,font=\small]
 \fill[sea!11] (-3.2142857,5)--(-1.4285714,0)--(3.9285714,0)--cycle;
 \draw[->,mute] (-4.6,0)--(5.15,0) node[right] {$X$};
 \draw[->,mute] (0,-.5)--(0,6.05) node[above] {$Y$};
 \draw[sea,very thick] (-4.04,5.578)--(3.9285714,0);
 \draw[rust,very thick] (-3.56,5.968)--(-1.4285714,0);
 \draw[densely dashed,mute] (-3.2142857,5)--(0,5) node[right] {$5$};
 \draw[thick,fill=white,deep] (-3.2142857,5) circle[radius=2.25pt];
 \node[anchor=east,deep] at (-3.41,4.84) {$(-45/14,5)$};
 \node[sea,anchor=west] at (.74,3.22) {$Y=2.75-.7X$};
 \draw[sea] (.72,3.12)--(.55,2.365);
 \node[rust,anchor=east] at (-2.97,1.5) {$Y=-4-2.8X$};
 \draw[rust] (-2.91,1.53)--(-1.98,1.544);
 \node[below=2pt] at (-1.4285714,0) {$-10/7$};
 \node[below=2pt] at (3.9285714,0) {$55/14$};
\end{tikzpicture}
\caption{Necessary projection bounds with $X=1000h^\top u'$ and $Y=1000(1-a^\top u')$. The shaded triangle is an outer bound. Its two oblique sides are excluded, so $Y<5$.}\label{triangle}
\end{figure}

\section{Source compression and construction of the bands}\label{bands}
\subsection{Allowing both range directions to rotate}
Return to \eqref{orientation}. Let $U=(e,b)$ and let $W_0$ have rows $(e+\gamma b+\ell p/2)^\top,b^\top$. Set $W=U^\top A=W_0+\delta W$. The restriction $W_0U$ has smallest singular value at least $(\sqrt5-1)/2$. Since $\norm{\delta W}\le\sigma$, $W$ and $A$ have rank two with the same row space. Using the Moore--Penrose inverse, define
\[
 \BP=(I-UU^\top)A W^\dagger,\qquad
 A=(U+\BP)W,\quad \norm{\BP}\le2\sigma,\quad
 U^\top\BP=0,\quad u^\top\BP=0 .
\]
Indeed $(I-UU^\top)A=(I-UU^\top)\Delta A$ and $W^\dagger W$ projects onto the row space. Orthogonality gives $\norm{U+\BP}\le\sqrt{1+4\sigma^2}$.

For any label $w$, introduce
\[
 \begin{aligned}
 t&=e^\top w,& h_b&=b^\top w,& x&=(t,h_b)^\top,& \Xg&=\BP^\top w,\\
 Q&=-P(u+w)+2zp,& f_*&=W_0 Q=(\ell z-t-\gamma h_b,-h_b)^\top .
 \end{aligned}
\]
The nonzero roots in \eqref{G} come from $z\Na$, where
\begin{equation}\label{reduced}
 \begin{aligned}
 \Na&=\sqrt D\, W E(U+\BP),&
 N_*&=\bmat{1&\gamma\\0&1}+f_*x^\top/D,\\
 \Na-N_*&=\sqrt D\,\delta W E(U+\BP)+ f_* \Xg^\top/D .
 \end{aligned}
\end{equation}
Here $W_0P\BP=0$. This last identity explains the absence of a term linear in $W_0P\BP$ despite the moving range.

An exact expansion will also be useful in the proof of the proposal. Put
\[
 \jj=\bmat{0&\gamma\\0&0},\quad
 \delta C=\delta W(U+P\BP),\quad C_1=\jj+\delta C,\quad
 f_w=WQ=f_*+\delta f .
\]
Then $\Na-I=C_1+f_w(x+\Xg)^\top/D$. Write its two roots as $y$ so the roots of $\Na$ are $1+y$. Expansion of the trace and determinant gives
\begin{equation}\label{quad}
 \begin{aligned}
 Dy^2+A_Ly+C_L&=0,\qquad L_0=t^2+h_b^2-\ell zt,\qquad C_0=\gamma t h_b,\\
 A_L&=L_0+C_0+\eps,\qquad C_L=C_0+\nu,\\
 \eps&=-D\tr\delta C-x^\top\delta f-\Xg^\top f_w,\\
 \nu&=D\det C_1+x^\top\adj(\delta C)f_w
     +x^\top\adj(\jj)\delta f+\Xg^\top\adj(C_1)f_w .
 \end{aligned}
\end{equation}
In particular, $\delta W$ and $\BP$ are the same for opposite probes and for neighbouring simplex vertices. Bounding their contributions separately at every label would lose useful cancellation.

\subsection{A scalar bin shared across the line}
Assume \eqref{I}. For $v=a-ch$ write $X=-e^\top v/c$ and $B=\norm{U^\top v}^2/c^2$ locally in this subsection. Decomposition along $h$ gives
\[
 \begin{aligned}
 |e^\top a|&\le13\sigma+.008\sqrt{1-.947^2},\\
 |u^\top v-1|&\le (32+13c)\sigma,\qquad
 |\gamma b^\top v|\le(12+8c)\sigma .
 \end{aligned}
\]
For the first bound apply $e^\top$ to $a-u$ and use $e^\top u=0$. The second uses $1-u^\top a=\norm{a-u}^2/2$. From
$X^2\le B\le(\norm v^2-(u^\top v)^2)/c^2$ we obtain
\begin{equation}\label{strip}
 X\ge.943,\quad .889\le B\le1.0004,\quad
 .943\le\ell X\le1.086,\quad .492\le\ell X-.45B\le.636 .
\end{equation}
For the last upper bound use monotonicity of $1.08\sqrt B-.45B$ on this interval. The 11 closed intervals
\begin{equation}\label{bins}
 I_j=[493+13j-\mathbf1_{\{j=0\}},\,506+13j]/1000,\qquad 0\le j\le10,
\end{equation}
cover the last scalar in \eqref{strip}. It is fixed on the whole line.

\subsection{Explicit band generation}
All endpoints below are rational. For a nonnegative rational $x$, the lower square root at scale $S=10^{25}$ is $\lfloor\sqrt{\lfloor S^2x\rfloor}\rfloor/S$ and the upper one adds $1/S$. Subscripts $l,h$ denote lower and upper bounds. For each $c,q,j$ bound $D$ by taking
\[
 2+2q+(1+c^2)q^2\ \pm\ 2|q|(32+13c)\sigma
\]
with the lower endpoint clipped to one. Enclose $z$ using the square roots of $1/D_h,1/D_l$. Define
\[
 h_q=c|q|,\quad T_q=|q|(c+.005),\qquad W_q=|q|(12+8c)\sigma .
\]
Then $\norm x\le T_q$, $|\gamma h_b|\le W_q$. We need an enclosure for
\[
 L_0=h_q^2 B+\sg(q)h_q z\ell X .
\]
For positive $q$ use \eqref{strip} directly. For negative $q$ write
\[
 L_0=-h_q z\big[(\ell X-.45B)+(.45-h_q/z)B\big].
\]
Intersect the bracketed interval obtained from $I_j$ with the direct interval for $\ell X-(h_q/z)B$ before multiplying by $-h_q z$. This retains cancellation close to a root transition. Denote the resulting bounds by $L_{0l},L_{0h}$.

By \eqref{reduced} and $u^\top\BP=U^\top\BP=0$,
\[
 \norm{\Xg}\le2\sigma |q|(.008+c\sqrt{1-.947^2}),\qquad
 \norm{f_*}\le1.08z_h+T_q+W_q .
\]
The row checks use \eqref{Ebound} and $\norm{U+\BP}\le1.000001$ to verify $\norm{\Na-N_*}\le E_0=1.85\sigma$. Enclose $-\tr(\Na-I)$ in $[h_l,h_h]$ by dividing $[L_{0l},L_{0h}]$ by $[D_l,D_h]$ and expanding both ends by $T_q W_q/D_l+2E_0$. For $|\det(\Na-I)|$ use
\[
 \Pi=\frac{T_q W_q}{D_l}
       +E_0\left(1+\frac{T_q(1.08z_h+1.66T_q)}{D_l}+E_0\right).
\]
Indeed $\det(N_*-I)=C_0/D$, and the first-order change of a two-by-two determinant is bounded by the nuclear norm of the original matrix times the operator norm of the change. The nuclear norm of $\jj$ is at most one, the other summand is rank one, and the nominal shear matrix has norm at most $(1+\sqrt5)/2<1.66$.

\begin{lemma}[Enclosure across a change of root type]\label{bandlemma}
Set $s_*=\max(0,h_l,-h_h)$ and take
\[
 M=\begin{cases}
 2\Pi/(s_*+\sqrt{s_*^2-4\Pi})&s_*^2>4\Pi,\\
 \sqrt\Pi&\text{otherwise}.
 \end{cases}
\]
Use a lower square root in the denominator and an upper square root in the second case. Then
\begin{equation}\label{Gband}
 z_l(1+(-h_h)_+-M)\le G\le z_h(1+(-h_l)_++M).
\end{equation}
\end{lemma}
\begin{proof}
Let $T_0=\tr(\Na-I)$. For real roots $y_1\ge y_2$, the distance from $y_1$ to $(T_0)_+$ equals the smaller absolute root. It is at most $\sqrt\Pi$, and the rationalized quadratic formula gives the first bound when $|T_0|\ge s_*>2\sqrt\Pi$. For a conjugate pair only the second case occurs. The distance of either root to $(T_0)_+$ equals its modulus. Apply the Lipschitz bound of Lemma~\ref{scalar} at $z(1+(T_0)_+)$, using the baseline for any negative real root. The lower bound is automatic if its right factor is negative.
\end{proof}

Round the lower endpoint of \eqref{Gband} down and its upper endpoint up to multiples of $10^{-10}$ and extend each by four further units of $10^{-10}$. These are exactly $L_{cqj},U_{cqj}$ in \eqref{test}. The program \code{bands.py} generates all 308 rows from these rules and checks the stated inequalities. The independent calculation in \code{independent\_bands.py} intersects the rectangle in $(\ell X,B)$ with the bin strip and takes extrema at its vertices for both endpoints of $z$. With 46-place directed square roots, this gives a matrix error below $1.648\sigma$ and a margin on each side exceeding $4.005\td{-10}$.

\begin{proposition}\label{acceptance}
Any orthonormal pair satisfying \eqref{I} for a source in $\src$ passes \eqref{test} for every admissible sequence of errors.
\end{proposition}
\begin{proof}
Choose on each line a bin containing its scalar in \eqref{bins}. The ideal $G$ lies at least $4\td{-10}>2\eta$ inside every corresponding interval. One $\eta$ covers the change to the observed transform, and a second $\eta$ is reserved by the test for a competitor. The decoder checks all bins without knowing the scalar.
\end{proof}

\section{The proposal in physical coordinates}\label{procedure}
This section specifies the decoder. The estimates below justify every division and the choices of scale. We write $\Nrm(x)=x/\norm x$ for nonzero $x$, and $\pr{x}$ for projection onto the orthogonal complement of $x$. The letters $a,h$ denote the current pair during the construction. Only the last, exactly orthonormalized pair enters the test.

\subsection{Opposite labels and simplex measurements}
Let $v_i$ be the ordered physical orthonormal basis. With $h_0=.01$ set
\begin{equation}\label{Finit}
 F_i=\frac{\Gt(h_0v_i)^{-1}-\Gt(-h_0v_i)^{-1}}{\sqrt2 h_0},
 \quad F_{\rm in}=\sum_{i=1}^{88}F_i v_i,\qquad c_0=\Nrm(F_{\rm in}).
\end{equation}
Use $R_0=3.9$ and define a two-reading statistic for any unit vector $v$ used below,
\begin{equation}\label{side}
 S(v)=\frac{2+R_0^2-\ph(-R_0v)-\ph(R_0v)}{R_0}.
\end{equation}
The linear term in $u^\top v$ from $D$ cancels in this sum. We use the sign of what remains to reduce the projection $\gamma b^\top v$. This explains why two opposite probes can determine a useful turning direction even though neither axis is known.

A simplex measurement at $v$ uses the 88 unit vertices $p_i$ of a regular simplex in $v^\perp$. With signed radius $r$ and step $\Delta>0$, compute
\begin{equation}\label{simplex}
 \begin{aligned}
 \phi_i&=\ph(-rv+\Delta p_i),& \bar\phi&=88^{-1}\sum_i\phi_i,\\
 H_r(v;\Delta)&=\frac{87}{88\Delta}\sum_i p_i\phi_i,&
 d_r&=-\frac{\bar\phi-1-r^2/2}{r}.
 \end{aligned}
\end{equation}
In particular $\sum_i p_i=0$ and $\sum_i p_ip_i^\top=(88/87)\pr{v}$. To construct the vertices set $q_0=\sum_i v_i/\sqrt{88}$ and reflect $\sqrt{88/87}(v_i-q_0/\sqrt{88})$ with Householder normal $q_0\pm v$. Use the plus sign for a nonnegative approximation to $q_0^\top v$ within $.01$, the minus sign otherwise. This keeps the normal bounded away from zero. Reuse the same reflection for both measurements at a given $v$. All such choices are fixed when made.

\subsection{Steering on an arc}
Measure $S_0=S(c_0)$. Set the skip flag if $|S_0|\le.0004$. Only in the non-skipped negative case measure $\Gt(-.38c_0)$. The following table selects the tangent $j$ from $H=H_r(c_0;\Delta)$ and the end parameter $T$.
\[
\begin{array}{lcccl}
\toprule
 \text{Condition}&r&\Delta/\sigma&j&T\\
\midrule
 \text{Skip or }S_0>0&3.9&15&-\Nrm(H)&.25\text{ if skip or }\norm H\ge.90,\text{ else }1\\
 \text{Remaining, }\Gt(-.38c_0)\ge.8663&.52&3&\Nrm(H)&.21\\
 \text{Remaining, }\Gt(-.38c_0)<.8663&.15&7&\Nrm(H)&.21\\
\bottomrule
\end{array}
\]
Write $v(t)=(c_0+tj)/\sqrt{1+t^2}$ and measure $S_m=S(v(T/2))$. On the skip branch this is the only midpoint pair and we return $v=c_0$ for the next stage. In particular even a small \emph{negative} $S_0$ on this branch uses $j=-\Nrm(H)$ and $T=.25$.

Otherwise bisect $[0,T]$ nine times, counting the preceding midpoint as the first. Replace the left endpoint if the midpoint reading has strictly the same sign as $S_0$, and the right endpoint otherwise. If the right endpoint never moved, take $v=v(T)$ and mark the endpoint case. There is no reading at $T$ in this rule. In every other non-skipped case let $l,r$ be the final endpoints. Both have readings and the left reading is nonzero. Use
\begin{equation}\label{secant}
 W(t)=\sqrt{1+t^2}\,|S(v(t))|,\qquad
 v=v\!\left(\frac{lW(r)+rW(l)}{W(l)+W(r)}\right).
\end{equation}
The procedure requires no monotonicity of the observed statistic. Choose the \emph{weak} setting in the endpoint case or when $|S_0|\le.0056$ and $|S_m|\le.024$. Choose the \emph{strong} setting otherwise. This rule also classifies skipped runs.

\subsection{Two measurements at the selected direction}
Use \eqref{simplex} first at $r_N=-.75$ and then at $r_M=3.9$. Denote the vectors by $N,M$ and the two scalar estimates by $d_N,d_M$. Set the steps according to
\begin{equation}\label{steps}
 (\Delta_N,\Delta_M)/\sigma=
 \begin{cases}
 (190,320)&\text{weak},\\
 (7,150)&\text{strong and }\norm N^2+d_N^2-1\le.30,\\
 (7,8)&\text{strong and }\norm N^2+d_N^2-1>.30.
 \end{cases}
\end{equation}
The strong setting uses the first measurement to choose the second step. With $r_N<0<r_M$, the main shear terms in the two gradients have opposite coefficients. The means provide an estimate of $u^\top v$ while a combination of the gradients estimates its tangent direction. Define $\ell_c=1.065$ and
\begin{equation}\label{nominal}
 \begin{aligned}
 D_i(q)&=2+r_i^2-2r_i q,&
 C_i(q)&=\frac{D_i(q)}{r_i\sqrt{1-q^2}-\ell_c/\sqrt{D_i(q)}},\\
 \ddh&=\frac{C_M(d_N)d_N-C_N(d_N)d_M}{C_M(d_N)-C_N(d_N)},&
 c_i&=C_i(\ddh),\qquad\omhat=c_M-c_N .
 \end{aligned}
\end{equation}
Let $J_d=M-N$ and set
\begin{equation}\label{frame}
 \begin{aligned}
 m&=\begin{cases}
 \Nrm(\pr{J_d}N)&\norm{J_d}\ge.18,\\
 \Nrm(c_M N-c_N M)&\norm{J_d}<.18,
 \end{cases}&
 \widehat t&=\sqrt{1-\ddh^2},\\
 a&=\ddh v+\widehat t m,&h&=-\widehat t v+\ddh m,\\
 j_0&=\pr m J_d,&\gh&=\norm{j_0}/\omhat .
 \end{aligned}
\end{equation}
Only form $n=\Nrm(j_0)$ if a correction below needs it. In particular $J_d=0$ is allowed.

\subsection{At most five pairs for correction}
Keep $a,h,n$ fixed during the scalar updates. For $x=h+La+z_0n$ take $r=2.7$ and use one pair $w_\epsilon=\epsilon r x$, $\epsilon=\pm1$, to compute
\begin{equation}\label{pairs}
 \begin{aligned}
 D_\epsilon^*&=2+r^2\norm x^2+2\epsilon r L,&
 c_\epsilon&=\frac{D_\epsilon^*}{\epsilon r-\ell_c/\sqrt{D_\epsilon^*}},\\
 Y_\epsilon&=\frac{\ph(w_\epsilon)-1-r^2\norm x^2/2}{\epsilon r},\\
 \widehat K&=\frac{Y_+-Y_-}{c_+-c_-},&
 \widehat D_x&=\frac{c_+Y_--c_-Y_+}{c_+-c_-}.
 \end{aligned}
\end{equation}
Choose a deterministic approximation $g_*$ to $\gh$ within $10^{-12}$. Use $g_c=.0039$ in the weak setting and $.0018$ in the strong setting.
\begin{enumerate}[label=\textup{(\roman*)}]
 \item If $g_*\le35\sigma$, take $y_a=y_h=0$ and omit $n$.
 \item If $35\sigma<g_*<g_c$, use $L=0$ and initialize $z_0=0$. Perform four updates
 \[
 z_0\gets z_0-\widehat K/\max(\gh,70\sigma).
 \]
 Use a fresh pair each time. If $g_*<150\sigma$, project each updated scalar onto $[-.16,.16]$. Put $y_a=0,\ y_h=z_0$.
 \item If $g_*\ge g_c$, let $\lambda_c=.82$. For each $L=\lambda_c,-\lambda_c$ independently start at zero and perform two updates $z_0\gets z_0-\widehat K/\gh$. For respective terminal values $z_+,z_-$ put
 \[
 y_a=(z_+-z_-)/(2\lambda_c),\qquad y_h=(z_++z_-)/2 .
 \]
\end{enumerate}
Orthonormalize $a+y_an,h+y_hn$ in this order to obtain $a',h'$, retaining the original pair in case (i). Use one last pair \eqref{pairs} with $r=2.1$, $x=h'$ and $L=z_0=0$. For $d_*=\widehat D_x$ return the rounded orthonormal version of
\begin{equation}\label{finalrot}
 a_f=\Nrm(a'+d_*h'),\qquad h_f=\Nrm(h'-d_*a').
\end{equation}

\subsection{Finite arithmetic and locked decisions}\label{arith}
In \code{decoder.py}, rational comparisons decide the signs, the extra reading and the norm tests. For example, for $q_i=(\phi_i-\bar\phi)/\Delta$ the simplex gives $\norm H^2=(87/88)\sum_i q_i^2$, and the same formula holds for differences of two arrays with the same simplex. The choice $g_*$ uses an interval midpoint within $10^{-13}$, with proof intervals overlapping all thresholds by $10^{-12}$. This includes the clipping decision. Rounding ties in the transform go upwards.

Other arithmetic uses fixed-point integer intervals, initially with 105 decimal places. Each label is enclosed coordinatewise within $10^{-26}$ of the chosen 26-place decimal vector. Its Euclidean discrepancy is less than $10^{-24}$. A check rejects any issued norm reaching 3.995. If a decision needs tighter arithmetic, the precision doubles and the computation reuses all previous queries and fixed choices. Continuity of each operation, including square root at zero, and the nonvanishing denominators proved below imply finite refinement for every promised source. The comparisons do not require deciding equality of arbitrary algebraic expressions. The count in Table~\ref{budget} includes every call after any refinement.

For the output, round $a_f,h_f$ to 26 places in this same sense, multiplying by $10^{26}$ to give integer vectors $A_f,H_f$. Set
\[
 H_f'=\norm{A_f}^2 H_f-(A_f^\top H_f)A_f,\qquad
 (a,h)=(\Nrm(A_f),\Nrm(H_f')) .
\]
This is an exact encoding of an orthonormal pair. The change in each unit vector is below $10^{-23}$ by the triangle inequality and the normalization bound $|\norm x-1|\le\norm{x-y}$ for unit $y$. Freeze this pair before applying \eqref{test}. Outside the source class the procedure can abstain, and we give no general termination guarantee there.

\section{The first 176 probes at multiple roots}\label{pilot}
\begin{lemma}\label{pilotle}
Put $\alpha=\ell/\sqrt8$. For all sources and errors,
\[
 \norm{F_{\rm in}-(u-\alpha e)}<.097 .
\]
If $\gamma\le.003$, the bound improves to $.043$. The error is uniform even at a repeated root of \eqref{quad}.
\end{lemma}
\begin{proof}
Fix $v_i$ in \eqref{Finit}. In this proof use $a_s=e^\top v_i$, $b_s=b^\top v_i$, $d_s=u^\top v_i$, with respective absolute values $a,b_*,d$. Put $r=\sqrt{a^2+b_*^2}$, $k=\gamma a_s b_s$, $B=r^2+k$. For the scalar $x=\pm h_0$ take $w=xv_i$, so $D=2+2xd_s+x^2$. Define
\[
 H=\Na-N_*,\qquad m=\tfrac12\tr(\Na-I),\qquad
 \chi=m^2-\det(\Na-I),\qquad J_x=\frac{D\chi}{2h_0^2}.
\]
The weighting of the discriminant by $D$ is forced by the reciprocal used in \eqref{Finit}. Indeed, for $C=\bmat{\ell z-x(a_s+\gamma b_s)\\-x b_s}(a_s,b_s)$ the exact expansion is
\begin{equation}\label{discriminant}
 \begin{aligned}
 J_x={}&\frac{(\ell za_s-xB)^2}{8D}-\frac{k}{2}
 +\frac{D\gamma H_{21}}{2h_0^2}\\
 &+\frac{\tr[(C-\frac12\tr(C)I)H]}{2x}
 +\frac D{2h_0^2}\left(\tfrac14(\tr H)^2-\det H\right).
 \end{aligned}
\end{equation}
The mixed term $-k/2$ is the same at the two signs.

\given{Coupling the two labels}
For $n=Q/D$, equation~\eqref{reduced} reads
\[
 H=\delta W(U+P\BP)+x\delta W n\,v_i^\top U+xWn\,v_i^\top\BP .
\]
Here $1.9801\le D\le2.0201$, $\norm{Dn}\le1.74$, $\norm{W_0n}<.40$ and $\norm{\sqrt D E}\le1$. Thus $\norm H\le1.009\sigma$ and $\norm{H_+-H_-}<.035\sigma$. For example $\norm Q^2\le D-1+4/D=3+(D-2)^2/D$ and $\norm{W_0Q}\le1.08z+1.62h_0$. Since $C$ has rank at most one, $(C-\adj C)/2=C-\tr(C)I/2$ has nuclear norm at most $\norm C\le.786r$. The last parenthesis in \eqref{discriminant} has modulus at most $\norm H^2$, by the difference of the two eigenvalues.

For the following bounds $\Delta$ denotes the positive-label value minus the negative-label value and $\Sigma$ their sum. Both $J_x$ lie in $[L,U_*]$ and $|\Delta J|\le j$, where
\begin{equation}\label{Jbound}
\begin{aligned}
 L&=.0304a^2-k/2-.0102\gamma-.002aB-.000045r-.00000003,\\
 U_*&=.0378a^2-k/2+.0102\gamma+.002aB+.000007B^2+.000045r+.00000003,\\
 j&=.004aB+.00018\gamma a+.000084r+.00000005\\
  &\hspace{1em}{}+d(.00155a^2+.0000004B^2+.0002\gamma).
\end{aligned}
\end{equation}
For the first term of \eqref{discriminant} use $|\Delta D^{-1}|,|\Delta D^{-2}|\le.01001d$. For the term involving $H_{21}$, take the difference of $DH_{21}$ \emph{before} taking absolute values. The constant matrix part contributes at most $.0002\gamma d(1+2\sigma)$ after scaling. The two terms involving $\delta W n$ contribute at most $.000174\gamma(a+2\sigma)$. The remaining term with $xD(W_0n)_2$ is even since $D(W_0 n)_2=-xb_s$. This use of the same perturbation prevents a coordinate-independent loss. The scalar comparisons in this proof are checked by rational arithmetic in \code{scalars.py}.

Write
\[
 R_*=\begin{cases}
 0&U_*<0,\\
 \min(\sqrt j,j/(2\sqrt L))&L>0,\\
 \sqrt j&\text{otherwise}.
 \end{cases}
\]
Then $|\Delta\sqrt{(J_x)_+}|\le R_*$. In particular this estimate does not require continuation of a real branch.

\given{The conjugate correction}
At either label,
\[
 \begin{aligned}
 G/z&=1+m+\sqrt{\chi_+}+c_x,\qquad c_x=(-\chi)_+\omega,\\
 \omega&=\frac12\sum_{t\in\{1+m,\,1+m+4/z\}}
               \frac1{\sqrt{t^2+(-\chi)_+}+t}.
 \end{aligned}
\]
This follows by rationalizing both distances in \eqref{G}. With $L_x=\sqrt{D/2}$, $M=L_xm/h_0$, $H_c=L_xc_x/h_0$ and $Y=M+\sqrt{(J_x)_+}+H_c$, we have
\begin{equation}\label{recip}
 \frac1{\sqrt2 h_0G}=\frac{L_x}{h_0}-Y+\frac{h_0Y^2}{L_x+h_0Y}.
\end{equation}
Direct estimates give
\[
 \begin{aligned}
 |\Delta L_x/h_0-d_s|&\le.00003d,& |\Delta M-\alpha a_s|&\le.00010r+.000010,\\
 |\Sigma M|&\le.010r+.00021,&
 |\Delta H_c|&\le.000041r+.0000012d+.0000008 .
 \end{aligned}
\]
Use $2\le\Sigma L_x\le2.00005$ and
\[
 M=\frac{(\ell a_s/D-xzB)x}{2\sqrt2 h_0}
       +\frac{L_x\tr H}{2h_0},\qquad
 H_c=\frac{h_0\omega(-J_x)_+}{L_x}.
\]
For the last bound, $\omega\le.29$ and $|\Delta\omega|\le.002$. The two absolute derivatives in $t$ are bounded by $.252,.0059$ and the total absolute derivative in $(-\chi)_+$ by $.14$, with $|\Delta m|<.004$, $|\Delta(4/z)|<.057$ and $|\chi|<.000032$.

We also obtain $|Y|\le.762r+.103$, $|\Sigma Y|\le2\sqrt{(U_*)_+}+.012r+.0003$ and $|\Delta Y|\le R_*+.39a+.00025r+.00002$. Since $L_x+h_0Y>.986$, the difference of the last terms of \eqref{recip} has absolute value at most
\[
 .01015|\Delta Y|\,|\Sigma Y|+
 .01029(.762r+.103)^2(.0101d+.01|\Delta Y|).
\]
Both readings have $G>.69$. The combined effect of \eqref{eta} on $F_i$ is below $4\td{-8}$. Bound the square in the last display by $.103^2+(.865^2-.103^2)r$ and collect terms. This yields
\begin{equation}\label{Ei}
 |F_i-d_s+\alpha a_s|\le E_i=
 1.018R_*+.009a\sqrt{(U_*)_+}+.0009r+.00008d+.00006.
\end{equation}

\given{Summation over the physical basis}
For $a^2+b_*^2+d^2\le1$ and both signs of $a_s b_s$, the following certificate verifies
\begin{equation}\label{weights}
 10^6 E_i^2\le w_1a^2+w_2 b_*^2+w_3 d^2+w_4a_s b_s+w_5 .
\end{equation}
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Closed interval of $\gamma$&$w_1$&$w_2$&$w_3$&$w_4$&$w_5$&$w_1+w_2+w_3+88w_5$\\
\midrule
$[0,.003]$&355&895&86&0&5&1776\\
$[.003,.006]$&405&1090&110&50&5&2045\\
$[.006,.013]$&650&1500&200&670&7&2966\\
$[.013,.025]$&1370&2060&250&1120&8&4384\\
$[.025,.05]$&3180&2150&240&2170&7&6186\\
$[.05,.11]$&4300&1900&260&2000&8&7164\\
$[.11,.35]$&5240&1210&630&850&11&8048\\
$[.35,.7]$&5400&850&1030&160&15&8600\\
$[.7,1]$&5550&800&1380&120&17&9226\\
\bottomrule
\end{tabular}
\end{center}
The program \code{odd.cpp} subdivides $[0,1]^3$ times each shear interval. It prunes boxes outside the ball and checks \eqref{weights} with outward intervals on the rest, using $0\le B\le1.5r^2$. The independent 21-place calculation \code{smallpilot.py} uses 52,434 terminal boxes including exclusions. Orthogonality gives $\sum_i a_s b_s=0$ and each of the three sums of squares is one. Hence the last column bounds $10^6\norm{F_{\rm in}-u+\alpha e}^2$, proving the lemma.
\end{proof}

\given{Initial cap}
Hereafter, for a unit direction $v$ define
\begin{equation}\label{capvars}
 s=-e^\top v,\quad d=u^\top v,\quad \beta=b^\top v,\quad
 \rho=\norm{(I-uu^\top-ee^\top-bb^\top)v}.
\end{equation}
At $v=c_0$ the distance of $u-\alpha e$ to the line $\R c_0$ gives
\[
 d+\alpha s\ge\sqrt{1+\alpha^2-.097^2},\qquad
 \rho^2+\beta^2\le .097^2/(1+\alpha^2).
\]
The positive sign follows from the error bound before normalization. Thus
\begin{equation}\label{initialcap}
 .244\le s\le.444,\quad .89\le d\le.971,\quad
 \rho^2+\beta^2\le.00837,\qquad
 \frac{s}{\sqrt{1-d^2}}\ge\sqrt{1-(.097/\alpha)^2}>.961 .
\end{equation}
For $\gamma\le.003$ we may use the $.043$ radius instead, with $.29\le s\le.4$ and $\sqrt{\rho^2+\beta^2}\le.041$. The bounds follow by projecting the cap onto $e,u$ and their common orthogonal complement.

\section{Selecting a differentiable set of probes}\label{turn}
\subsection{Derivative bounds for one common perturbation}\label{triples}
We give the estimates used by the interval calculations. For a scalar, vector or matrix function, a triple bounds its norm, first directional derivative norm and second derivative norm along any one unit direction. Multiply triples by the Leibniz rule, so the last component of a product is $a_2b_0+2a_1b_1+a_0b_2$. In \eqref{quad} let $r=\sqrt{D-1}$, $q=\norm x$, $\chi_c=1.00001\sigma$. The triples
\begin{equation}\label{tripleseq}
 \begin{aligned}
 \mathcal D&=(D,2r,2),\quad \mathcal X=(q,1,0),\quad
 \mathcal B=(\norm{\Xg},2\sigma,0),\\
 \mathcal Q&=(\sqrt{D-1+4/D},\,\sqrt{1+4z^6r^2},\,2z^3(1+3r^2/D)),\\
 \mathcal F&=\left(\norm{f_*},\frac{\gamma+\sqrt{4+\gamma^2}}2+\ell z^3r,\ell\mathcal Q_2/2\right)
                       +\sigma\mathcal Q
 \end{aligned}
\end{equation}
bound $D,x,\Xg,Q,f_w$. The expression for $\mathcal Q$ uses orthogonality of the $p$ and $p^\perp$ components. Linearity of the two-dimensional adjugate, $\norm{\delta C}\le\chi_c$ and $|\det C_1|\le\chi_c(\gamma+\chi_c)$ give triples for $\eps,\nu$,
\begin{equation}\label{EV}
 \begin{aligned}
 \mathcal E&=2\chi_c\mathcal D+\sigma\mathcal X\mathcal Q+\mathcal B\mathcal F,\\
 \mathcal V&=\chi_c(\gamma+\chi_c)\mathcal D+\chi_c\mathcal X\mathcal F
             +\sigma\gamma(|t|,1,0)\mathcal Q\\
 &\quad+\mathcal B\big(\gamma(|h_b|,1,0)+\sigma\gamma\mathcal Q+\chi_c\mathcal F\big).
 \end{aligned}
\end{equation}
The final term uses the second coordinate of $f_*$. In particular $\adj(\jj)$ has only one potentially nonzero entry. This gives the dependence on $|h_b|$ instead of a bound by the entire vector. The implementation is in \code{geometry.hpp}.

\subsection{Determining a side from measured radii}\label{sign}
For $v$ as in \eqref{capvars} put $k=\gamma\beta$. At $w=-rv$, $r=\pm R_0$, we have $t=rs$, $h_b=-r\beta$, $C_0=-R_0^2sk$. The two terms $(D/2-\ph)/R_0$ sum to $S(v)$. On the real branch let $y$ be the larger shifted root. If $s>0$, $1+y>0$ and $A_L+Dy>0$, the noiseless contribution is
\begin{equation}\label{sideformula}
 \frac{D/2-\phi}{R_0}=\mathscr H_r\left(k-\frac{\nu}{R_0^2s}\right),
 \qquad
 \mathscr H_r=\frac{DR_0s(1+y/2)}{(A_L+Dy)(1+y)^2}.
\end{equation}
This follows from $\phi=D/(2(1+y)^2)$ and $y(A_L+Dy)=-C_L$. For $v=u=p$, $\gamma=0$, $\ell=1$ and $\Delta A=0$, we have $s=A_L=y=0$, so the quotient is undefined.

For both far labels $9.41\le D\le25.01$. By \eqref{EV}, with $q\le R_0$, $\norm{\Xg}\le2R_0\sigma$, $\norm Q\le5.1$ and $\norm{f_w}\le.33\ell+1.62R_0+5.1\sigma$, we have $|\eps|+|\nu|<.0003$ and $|A_L|<25$. Since $s^2+\beta^2\le1-d^2$,
\[
 A_L\le1.5R_0^2(1-d^2)+1.08R_0/\sqrt{9.41}+.0003<2D-7 .
\]
Consequently $G\ge z(1-A_L/(2D))>.02$, including at coalescence. When $C_L<0$, the larger $y$ is positive. When $C_L>0$ and $L_0+\eps-\nu>0$, the real roots give $G<z$, and a conjugate pair gives
\[
 G\le|\mu|=z\sqrt{1-(L_0+\eps-\nu)/D}<z .
\]
For $s\ge.117$, $L_0\ge R_0s(R_0s-1.08/\sqrt{9.41})>.047$. If $|C_L|>1.5\td{-8}$, the sign just derived survives the reading error. Indeed $|y|\le\eta\sqrt D$ on the real branch would imply $|C_L|\le |y|(|A_L|+D|y|)<1.5\td{-8}$. On the conjugate branch the modulus bound suffices.

\begin{checkpt}[Initial side]\label{initialside}
On the initial cap the programs \code{sign.cpp} and \code{signplus.cpp} use \eqref{EV} and \eqref{sideformula}. The following bounds apply to the sum of the two real coefficients and the total error relative to $k\sum_r\mathscr H_r$,
\[
\begin{array}{lcc}
\toprule
 \text{Range}&\sum_r\mathscr H_r&\text{Absolute error}\\
\midrule
 |k|\le100\sigma&(17,39)&<280\sigma\\
 |k|\le400\sigma&(16,40)&<310\sigma\\
 \gamma\le.0002&(16,40)&<67\sigma\\
\bottomrule
\end{array}
\]
The programs check $|y|<.01$ on the first two domains. There $G>.19$, so each reading contributes less than $\eta/(R_0(.19-\eta)^3)<5\td{-9}$ of error. The third row uses the smaller cap.
\end{checkpt}

For $|k|\ge400\sigma$ the two observed contributions have the same sign as $k$ by the preceding bounds. Suppose $|S_0|\le.0056$. Then $|D/2-\ph|\le R_0(.0056)$ on either side. The conjugate modulus estimate would give a noiseless discrepancy at least $(L_0+\eps-\nu)/2>.25$. In the real case we can invert any such bound $|S|\le b$ with same-sign contributions and $2R_0b<D$ to get
\begin{equation}\label{invert}
 (1+2R_0b/D)^{-1/2}-\eta\sqrt D\le 1+y
 \le (1-2R_0b/D)^{-1/2}+\eta\sqrt D .
\end{equation}
Here $|y|<.0024$. Substituting
$(A_L+Dy)(1+y)=L_0+\eps+Dy-\nu$ in \eqref{sideformula}, the check in \code{bridge.cpp} gives $\sum_r\mathscr H_r>16$ with effective error below $12\sigma$ on each side in units of $k$. This contradicts $16(400-12)\sigma>.0056$.

Combining the ranges in Certificate~\ref{initialside} gives
\begin{equation}\label{signrules}
 \begin{aligned}
 |S_0|\le.0004&\ \Longrightarrow\ |k|\le40\sigma,\\
 |S_0|>.0004&\ \Longrightarrow\ \sg S_0=\sg k,\quad |k|\ge3\sigma,\\
 |S_0|\le.0056&\ \Longrightarrow\ |k|\le400\sigma .
 \end{aligned}
\end{equation}
For example $17(40)-280=400$ and $39(3)+280<400$ in units of $\sigma$. If $\gamma\le.003$, the smaller cap gives $|\beta|\le.041$ and hence $|S_0|\le.0056$. If $\gamma\le.0002$, the last row of the certificate forces a skip.

\subsection{One extra reading for a negative sign}
Suppose $k<0$ and the decoder did not skip. Write $B=\beta^2$, $c=s\gamma|\beta|$ in this subsection. For $r>0$ set
\[
 D_r=2+r^2-2rd,\qquad F_r=\ell s/\sqrt{D_r}-r(s^2+B),\qquad
 \Delta_r=r^2\big[(F_r-rc)^2-4D_rc\big].
\]
This is the unperturbed discriminant in \eqref{quad}. In the ranges used here $F_r-rc>0$, so it decreases with $c$. To solve $\Delta_r=fD_r^2$ for the smaller critical value put
\[
 x=F_r^2-fD_r^2/r^2,\qquad p_r=2D_r+rF_r,\qquad
 c(r,f)=\frac{x}{p_r+\sqrt{p_r^2-r^2x}} .
\]
Let $c_a=c(.15,-.0035^2)$ and $c_b=c(.52,.017^2)$.

At the extra label $r=.38$, set $z=D_r^{-1/2}$, $X=rF_r/D_r$, $h=r^2/D_r$. The trace and determinant of $N_*-I$ are $X-hc,hc$. The range graph bounds the matrix error by $1.185\sigma$ and determinant error by $1.357\sigma$. Allow $4\sigma,2\sigma$ for trace and determinant, respectively.
\begin{itemize}
\item If $c\le c_a$, put $t=X-hc_a-4\sigma>0$. The larger real root or the real part of the conjugate pair gives
\[
 G\ge z\left(1+t/2+\sqrt{(t^2/4-hc_a-2\sigma)_+}\right)>.86630001 .
\]
\item If $c\ge c_b$, put $m=X-hc_b+4\sigma>0$, $B_1=1+X+6\sigma$. The respective upper bounds for real and conjugate roots are
\[
 \begin{aligned}
 G&\le z\left(1+m/2+\sqrt{(m^2/4-hc_b+2\sigma)_+}\right)<.86629999,\\
 G&\le (z\sqrt{B_1}+\sqrt{16+4z(2+m)+z^2B_1}-4)/2<.86629999 .
 \end{aligned}
\]
If the actual shifted trace is negative and the determinant nonnegative, both real shifted roots are nonpositive. For a negative determinant the larger root increases with the trace. These facts cover the first inequality even with a negative actual trace.
\end{itemize}
The threshold comparisons use 46,623 interval nodes in \code{phase.cpp} over the cap in \secref{pilot}. The separate $.38$ selector check in \code{smallpilot.py} uses 31,488 terminal boxes, including exclusions. Thus the high reading implies $c<c_b$ and the low reading implies $c>c_a$.

To transfer the conclusion to each entire simplex segment, let $D_0,A_0^*,C_0$ be the centre denominator and unperturbed coefficients. Let $E_A,E_C$ bound the perturbations at the centre plus the step times the respective derivative bounds, and $r_D$ the change in $D$. The discriminant changes by at most
\[
 E_A(2|A_0^*|+E_A)+4r_D|C_0|+4(D_0+r_D)E_C.
\]
The discriminant in \code{bridge.cpp} is above $.000442$ throughout the $.52$ segments and below $-.0000188$ throughout the $.15$ segments. A uniform finite-increment estimate in \code{smallpilot.py} gives the sufficient bounds $.0004402$ and $-.00001855$, respectively. The observed branch thus permits differentiation throughout these segments without a global separation assumption.

\subsection{The real branch and the joint simplex error}\label{realderiv}
Write $A,C$ for $A_L,C_L$ locally. At a centre $w=-r_0v$ let $S=\sqrt{A^2-4DC}>0$, $y=(S-A)/(2D)$ and $V_y=1+y$. On the real segments used below the bounds verify $y\ge-.2$. Lemma~\ref{scalar} then identifies $zV_y$ as the actual transformed signal. Implicit differentiation of \eqref{quad} gives
\begin{equation}\label{grad}
 H_{r_0}=\pr{v}(X_u u+X_e e+X_b b)+\delta,\qquad
 \begin{aligned}
 X_u&=V_y^{-2}+(2Dy^2+\ell zty)/(SV_y^3),\\
 X_e&=D[(2t-\ell z)y+\gamma h_b V_y]/(SV_y^3),\\
 X_b&=D[2h_b y+\gamma tV_y]/(SV_y^3).
 \end{aligned}
\end{equation}
The part of $\norm\delta$ at zero step is bounded by $D(\mathcal E_1|y|+\mathcal V_1)/(SV_y^3)$. The coefficients retain the actual $y,S$.

Use whole-segment bounds in the following estimates. From \eqref{simplex}, $D$ varies by at most $2\Delta\sqrt{1-d^2}+\Delta^2$, the coordinates $t,h_b$ by at most $\Delta$, and $\norm{\Xg}$ increases by at most $2\sigma\Delta$. For $r=\sqrt{D-1}$ and $q=\norm x$ define
\begin{equation}\label{joint}
\begin{aligned}
 A_1&=\norm{(2t+\gamma h_b-\ell z,2h_b+\gamma t)}+\ell z^3 |t|r+\mathcal E_1,\\
 A_2&=2+\gamma+2\ell z^3r+\ell |t|\mathcal Q_2/2+\mathcal E_2,\\
 Y_1&=(2r |y|^2+A_1|y|+\gamma q+\mathcal V_1)/S,\\
 Y_2&=\big(2|y|^2+A_2|y|+\gamma+\mathcal V_2+
       2(4r|y|+A_1)Y_1+2D Y_1^2\big)/S .
\end{aligned}
\end{equation}
Differentiating the quadratic once and twice gives $|y'|\le Y_1$, $|y''|\le Y_2$. A separate point may be selected on each of 88 segments. The Euclidean norms of the 88 first and second derivatives at these points admit the joint bounds
\[
 \begin{aligned}
 B_1&=\min(9.39Y_1,1.006Y_1+9.39\Delta Y_2),\\
 B_2&=\big(9.39(2|y|^2+A_2|y|+\mathcal V_2)+1.43\gamma+
        2(4r|y|+A_1)B_1+2D Y_1 B_1\big)/S .
 \end{aligned}
\]
For the first bound, transport each derivative back once to the common centre, where the simplex operator norm is $\sqrt{88/87}<1.006$. For the second, use $\norm{((y_i')^2)_i}\le Y_1B_1$ and
\[
 \sum_i[2(e^\top p_i)(b^\top p_i)]^2\le
 \sum_i\big[(e^\top p_i)^2+(b^\top p_i)^2\big]\le2\cdot88/87.
\]
The first inequality uses $(e^\top p_i)^2+(b^\top p_i)^2\le1$.

Since $\phi=D/(2V_y^2)$, the vector of values $\phi''/2$ has norm at most
\[
 B_F=\frac{9.39}{2V_y^2}+
 \frac{2(\sqrt{1-d^2}+\Delta)B_1+D B_2/2}{V_y^3}
 +\frac{3D Y_1 B_1}{2V_y^4}.
\]
The synthesis operator with columns $(87/88)p_i$ has norm below one. Taylor's formula therefore adds to the zero-step gradient error at most
\begin{equation}\label{taylor}
 \Delta B_F+\frac{9.39\eta}{\Delta(\inf G-\eta)^3}+10^{-8}.
\end{equation}
The last term reserves arithmetic slack. The mean error is at most $\Delta^2 B_F/9.32+\eta/(\inf G-\eta)^3+10^{-12}$. For the two frame measurements subtract $1/2$ from every $\phi''/2$. The zero vertex sum leaves the gradient unchanged and permits $9.39|V_y^{-2}-1|/2$ as the first term in $B_F$. Restore $\Delta^2/2$ to the mean.

\subsection{The conjugate branch and the steering tangent}
When the discriminant is strictly negative on the segment, write
\[
 T=z(2-A/D),\quad H=\frac{1-(A-C)/D}{D},\quad
 m=\sqrt H,\enspace n_1=\sqrt{H+4T+16},\enspace G=(m+n_1-4)/2 .
\]
Then $\phi_T=-1/(n_1 G^3)$, $\phi_H=-(1/m+1/n_1)/(4G^3)$. Put $\phi_A=-z^3\phi_T-z^4\phi_H$, $\phi_C=z^4\phi_H$. The coefficients of \eqref{grad} become
\begin{equation}\label{complexderiv}
 \begin{aligned}
 X_u&=(-2+3A/D)z^3\phi_T+(-2+4(A-C)/D)z^4\phi_H+\ell z^3t\phi_A,\\
 X_e&=(2t+\gamma h_b-\ell z)\phi_A+\gamma h_b\phi_C,\\
 X_b&=(2h_b+\gamma t)\phi_A+\gamma t\phi_C .
 \end{aligned}
\end{equation}
The zero-step remainder is at most $|\phi_A|\mathcal E_1+|\phi_C|\mathcal V_1$. Replace $B_F$ in \eqref{taylor} by $9.39\sup|\phi''|/2$. The routine \code{cmstage} applies product rules to $T=2z-z^3A$, $H=z^2-z^4(A-C)$ and the two square roots, using
$|(\sqrt x)''|\le |x''|/(2\sqrt x)+|x'|^2/(4x^{3/2})$.

\given{Two sign conventions}
For non-skipped runs set $\iota=\sg S_0=\sg\beta$ by \eqref{signrules}. On the skip branch use $\iota=\sg\beta$ only to express the proof coordinates, covering both signs and allowing either at zero. In the basis $u,-e,\iota b$, the initial direction has coordinates $d,s,B=|\beta|$ and a residual vector of length $\rho$. Put
\[
 \begin{aligned}
 (X,Y,Z)&=(X_u,X_e,\iota X_b),& C_*&=Xd-Ys+ZB,\\
 H^*&=Xu+Ye+Z\iota b-C_*c_0,& V_*&=Xs+Yd,\\
 W_*&=Zd-XB,& J_*&=Zs+YB .
 \end{aligned}
\]
The identity
\[
 \norm{H^*}^2=V_*^2+W_*^2+J_*^2+\rho^2(X^2+Y^2+Z^2)
\]
avoids cancellation. The interval checks give $\norm{H^*}>2\varepsilon_H$, where $\varepsilon_H$ is the total norm error just derived. The operational tangent is $-\iota\Nrm(H_r)$ in a non-skipped run and always $-\Nrm(H_r)$ in a skipped run. Neither the proof coordinate sign nor a true derivative enters the decoder.

\section{Steering without a monotonicity assumption}\label{arc}
\subsection{Reachable parts of the arc}
Write $\varsigma=\iota$ on a non-skipped run and $\varsigma=1$ on a skipped run, so $j=-\varsigma\Nrm(H_r)$. Compute the components of $H^*$ in the directions $-e,u,\iota b$ by
\[
 P_s=-dV_*-BJ_*-Y\rho^2,\quad
 P_u=sV_*-BW_*+X\rho^2,\quad
 P_b=dW_*+sJ_*+Z\rho^2 .
\]
Expand each by $[-\varepsilon_H,\varepsilon_H]$, divide by $\norm{H^*}+[-\varepsilon_H,\varepsilon_H]$ and multiply respectively by $-\varsigma,-\varsigma,\varsigma$. This encloses $E_j=-e^\top j$, $U_j=u^\top j$, $B_j=-\iota b^\top j$. With $n_t=\sqrt{1+t^2}$, along the arc we have
\begin{equation}\label{trajectory}
 s_t=(s+t E_j)/n_t,\qquad d_t=(d+t U_j)/n_t,\qquad
 \beta_t=\iota(B-tB_j)/n_t .
\end{equation}
Only non-skipped runs enter the following bisection argument. The complete arc has $s_t\ge.117$ on the positive side and $s_t\ge.025$ on the negative side, as checked below. After crossing the true zero on the positive side we can apply both root cases of \secref{sign}. On the negative side after crossing, a sufficiently large positive $k_t=\gamma\beta_t$ forces $C_L<0$ and hence positive signal.

To enclose all possible last left endpoints, start with their upper bound $m=T$. On $0\le t\le m$ let $s_l,s_h$ enclose $s_t$ and $B_h$ bound $|\beta_t|$. Put
\begin{equation}\label{overshoot}
 \begin{aligned}
 f_h&=\sqrt{(1.08\cdot.33+R_0(s_h+\gamma B_h))^2+R_0^2 B_h^2},\\
 E_*&=\frac{\sigma}{R_0^2s_l}
 \left(25.02\gamma+R_0\sqrt{s_h^2+B_h^2}f_h+
 5.1\gamma R_0s_h+2R_0^2\gamma B_h+.030\right).
 \end{aligned}
\end{equation}
By \eqref{EV}, $R_0^2s_l E_*\ge|\nu|+1.5\td{-8}$. Use $D\le25.01$, $\norm Q\le5.1$, $\norm{\Xg}\le2\sigma R_0$, $\norm{f_w}\le f_h+5.1\sigma$. Of the term $.030$ inside the parentheses, $.015$ pays for the reading, and \code{scalars.py} checks the remaining allowance. Thus the left endpoint, whose measured sign still agrees with the initial sign, must satisfy $\gamma(tB_j-B)/n_t\le E_*$. If the lower bound for $B_j$ is positive, update the upper bound using
\[
 m\gets\min\big(m,(B+E_*\sqrt{1+m^2}/\gamma)/B_j\big)
\]
with outward rounding. Otherwise retain it. After four such refinements add $T/512$ and cap at $T$. This encloses both final endpoints. In particular it includes $T$ when the final left endpoint equals $T-T/512$.

\given{Projection bounds on the retained segment}
When positive, $(s+tE_j)/n_t$ and $(d+tU_j)/n_t$ attain their minima at endpoints. With $N_H=\norm{H_r}$, the residual component satisfies
\[
 \frac{\rho_t}{s_t}\le
 \frac{\rho|1+\iota C_*t/N_H|+\varepsilon_H t/N_H}{s+t E_j}.
\]
An alternative numerator is $\rho+t\min(1,(|C_*|\rho+\varepsilon_H)/N_H)$. These ratios and $|B-tB_j|/(s+tE_j)$ admit endpoint bounds since each signed linear-fractional piece is monotone or constant.

\begin{checkpt}[Continuous arc coverage]\label{arccert}
Use each row of the pilot table with its error radius $\delta_0$ (the bounds $.043,.046,.055,.067,.079,.085,.090,.093,.097$ in order). For $\alpha=\ell/\sqrt8$, $A_*=1+\alpha^2$, $M_*=\sqrt{A_*-\delta_0^2}$ subdivide $s,\ell,B,\gamma$ subject to
\[
 \rho^2+B^2\le\delta_0^2/A_*-A_*(s-\alpha M_*/A_*)^2,\qquad
 d^2=1-s^2-B^2-\rho^2 .
\]
These inequalities follow by squaring $d+\alpha s\ge M_*$. For each row there is a positive branch and two possible negative branches. The 27 groups in \code{endpoints.cpp} use 160,047 nodes. They verify the full-arc bounds above and, on the retained segment,
\begin{equation}\label{retained}
 s_t\ge.233,\quad d_t\ge.28,\quad \rho_t/s_t\le.302,\quad
 |\beta_t|/s_t\le.345,\qquad \gamma T\le.25 .
\end{equation}
Every possible endpoint case has $\gamma T\le.0165$. When $\iota\gamma\beta_T>45\sigma$ in such a case, the calculation separately bounds $s_T\ge.765$, $\gamma\le.02$ and $|\gamma\beta_T|\le390\sigma$, with the further bounds below. The checks of skipped midpoints use both coordinate signs with the fixed operational sign.
\end{checkpt}

\subsection{Weighted secant and the unmeasured endpoint}
On \eqref{retained}, $\mathcal V_0/(R_0^2 s_t)+3\td{-8}<8.757\sigma$. Thus for $|\gamma\beta_t|>11\sigma$ the observed sign is correct, without a prior assumption of real roots. Suppose first that the right endpoint moved. The rational statistic has opposite signs at the two endpoints, counting zero on the right. The function
\[
 \kappa(t)=n_t\gamma\beta_t=\iota\gamma(B-tB_j)
\]
is affine. If the true endpoint signs agree, at least one endpoint has $|\gamma\beta_t|\le11\sigma$. If they differ, use the variation of $\kappa$ directly. In both cases
\[
 |k_l|+|k_r|\le .25/512+2\sqrt2\cdot11\sigma<521\sigma,\qquad k_i=\gamma\beta_i.
\]

\given{Relative response on the last interval}
The program \code{secant.cpp} uses overlapping closed intervals in $s$ of width $.003$ with starts spaced by $.001$. This covers both endpoints simultaneously since the arc has speed at most one and $|r-l|\le1/512$. Bound $1-d^2\in s^2[1,1.212]$ using \eqref{retained}. Both far probes now have real roots and $|y|<.0042$. Equation~\eqref{sideformula} gives
\[
 n_i S(v(i))=\mathcal H_i(\kappa_i+\xi_i),\qquad
 \mathcal H_i=\mathscr H_{R_0}+\mathscr H_{-R_0}>0,\qquad
 |\xi_i|\le\sqrt2\cdot11\sigma,\qquad i\in\{l,r\}.
\]
Here $G>.19$ and each coefficient exceeds one, using $L_0\le1.12t^2+.3564|t|$ and $|A_L+Dy-L_0|<.114$. To bound the ratio between the two responses put $h=1/512$, $C_0=-R_0^2sk$ and $S_*=\sqrt{A_L^2-4DC_L}$. Use
\[
 \begin{aligned}
 |\Delta L_0|&\le h[2R_0^2(s+|\beta|)+R_0\ell z(1+R_0 s z^2)],\\
 A_L+D y&=L_0+\eps+C_0\left(1-\frac{2D}{A_L+S_*}\right)
              -\frac{2D\nu}{A_L+S_*}.
 \end{aligned}
\]
Evaluate the first bound along the segment joining the two projections. In the second use the $521\sigma$ bound once for the sum of the two $|C_0|$ terms after extracting $R_0^2s$. Bounding the remaining factors of \eqref{sideformula} gives a ratio below $1.152$. We use $1.22$.

Let $\lambda$ be the right endpoint weight in \eqref{secant}. Replacing it by $\lambda\mathcal H_r/((1-\lambda)\mathcal H_l+\lambda\mathcal H_r)$ makes the weighted sum of $\kappa_i+\xi_i$ vanish. Maximizing the absolute weight difference on $[0,1]$ and using the affine variation gives
\begin{equation}\label{secantbound}
 |\gamma\beta|\le\sqrt2\cdot11\sigma+
 \frac{\sqrt{1.22}-1}{\sqrt{1.22}+1}\frac{.25}{512}<45\sigma .
\end{equation}
If the right endpoint never moved, only the last left sign is known. Should the true sign at $T$ be reversed, the overshoot is at most $11\sigma+.0165/512<45\sigma$ by Certificate~\ref{arccert}. If it is still on the initial side and exceeds $45\sigma$, we must keep the exceptional endpoint range in that certificate. The secant estimate does not apply there.

\subsection{The final cap and the two step settings}\label{finalcap}
Put $\omega=\sqrt{\rho^2+\beta^2}/s$ at the selected direction. All cases have $d\ge.28$. The following bounds include a skip by \eqref{initialcap} and \eqref{signrules}. For the ordinary case use
$|\beta|/s\le\min\{|\beta|_{\max}/s,45\sigma/(\gamma s)\}$ when $\gamma>0$. For an exceptional endpoint use its endpoint projection directly.
\begin{center}
\begin{tabularx}{\linewidth}{@{}lX@{}}
\toprule
Case & Bounds in addition to $d\ge.28$\\
\midrule
Ordinary & $s\ge.233$, $|\gamma\beta|\le45\sigma$, $\omega\le.302$.\\
Ordinary, $\gamma\le.003$ & $|\beta|/s\le.16$. Only if $s>.475$ use the sharper $\omega\le.223$. Retain $.302$ at $s=.475$.\\
$\gamma\le.0002$ & A skip is forced, $.29\le s\le.4$ and $\omega\le.125$.\\
Exceptional endpoint & $s\ge.765$, $\gamma\le.02$, $|\gamma\beta|\le390\sigma$ and $\omega\le.23$.\\
Exceptional, $\gamma\le.006$ & $|\beta|/s\le.14$. If also $\gamma\le.003$, use $\omega\le.15$.\\
\bottomrule
\end{tabularx}
\end{center}

In the endpoint case $\gamma\le.0165/.21<.08$. In the other cases \code{flag.cpp} checks the following implications. For $\gamma\le.003$ the initial reading is small by \eqref{signrules} and direct quadratic bounds give $|S_m|<.024$. If $\gamma\ge.08$ and $|S_0|\le.0056$, the midpoint has $s_m>.126$, $d_m>.32$, $|\gamma\beta_m|>.003$ and $|\beta_m|\le.506$. The two contributions have the same sign. If $|S_m|\le.024$, the side $t=-R_0s_m$ must have real roots since otherwise its modulus bound alone exceeds the threshold. Equation~\eqref{invert} gives $|y|<.0051$ there, with $D>19.706$. For $t_0=R_0s_m$, \eqref{sideformula} and the denominator identity after \eqref{invert} give the verified inequality
\[
 \frac{.994D t_0(|\gamma\beta_m|-40\sigma)}
 {t_0^2+R_0^2\beta_m^2+1.08t_0/\sqrt D+.0003+.0051D}>.02401 .
\]
The numerator includes allowances for perturbation and observation. This single contribution contradicts the proposed small magnitude. Therefore weak implies $\gamma\le.08$ and strong implies $\gamma\ge.003$. We allow both throughout the overlap, including its endpoints.

The independent arc calculation uses 13-place integer intervals, 148,909 steering nodes and 17,464 further nodes for the settings and skipped cases. It retains the reviewed derivative formulas in the original headers. Its finer response estimate is below $1.150864$ with $|y|<.004011$. The proof above uses the looser bounds.

\section{Recovering a frame from two simplex gradients}\label{frameproof}
\subsection{The shared unknown direction}
Use the selected $v$ and put
\[
 T=\sqrt{1-d^2},\qquad x=s/T=1/\sqrt{1+\omega^2},\qquad
 c_x=\sqrt{1-x^2},\qquad k=\gamma\beta .
\]
Here $T$ is a projection length. The arc parameter is no longer needed. For $i=M,N$ take $r=r_i$, $t=rs$, $h_b=-r\beta$, $S=\sqrt{A_L^2-4DC_L}$, $y=(S-A_L)/(2D)$ and $V_y=1+y$. Define
\begin{equation}\label{Ji}
 \begin{aligned}
 B&=L_0+\eps+Dy,&
 J_i&=\frac{Dt}{SV_y^2}\left(1-\frac{2h_b^2}{B}\right),\\
 \zeta_i&=\frac{t^2-h_b^2-\eps-Dy}{B-2h_b^2},&
 Y_i^e&=-\frac{D(2t-\ell z)\nu}{SV_y^3B},\qquad
 Z_i^e=-\frac{2Dh_b\nu}{SV_y^3B}.
 \end{aligned}
\end{equation}
The quadratic identity $y=(r^2skV_y-\nu)/B$ in \eqref{grad} gives
\begin{equation}\label{twoH}
 H_i=\pr{v}\{X_i u+(J_i\zeta_i k/s+Y_i^e)e+(J_i\gamma+Z_i^e)b\}
      +\delta_i,\qquad X_i=X_u ,
\end{equation}
where $H_M=M$, $H_N=N$. Section~\ref{realderiv} bounds the errors $\delta_i$. The continuous checks using \code{core.hpp} certify the real dominant branches throughout these segments, all required denominators and $J_M>0>J_N$.

In applying \eqref{steps} the squared norm of the projection of $Xu+Ye+Zb$ is
\[
 X^2 T^2+Y^2(1-s^2)+Z^2(1-\beta^2)
 +2XYds+2Z\beta(Ys-Xd).
\]
Take the square root, expand by $\norm{\delta_N}$ and intersect with the nonnegative axis. Together with $d_N$ this bounds the actual step decision. If a box straddles the threshold, the check retains both possible steps.

\subsection{Mean error and comparison with the nominal weights}
At the centre of each measurement,
\[
 R_i=\frac{Drs(1+y/2)}{(A_L+Dy)V_y^2},\qquad
 d_i=d+R_i\left(k-\frac{\nu_i}{r_i^2s}\right)+\delta_i^d.
\]
The mean error in \secref{realderiv} divided by $|r_i|$ bounds $|\delta_i^d|$. First use
$|Dy(1+y/2)/(rV_y^2)|+|\delta_i^d|$ for $|d_i-d|$. The actual factors $R_i,J_i$ can be close to scaled nominal weights. We keep their differences explicit. For $T_q=\sqrt{1-q^2}$, $z_q=D_i(q)^{-1/2}$ let
\[
 F_i^c=C_i(q)/C_i(d),\quad P_i=t^2(1-\ell_c z/(rT)),\quad
 E_i^c=h_b^2+t z(\ell_c x-\ell)+\eps+C_0 .
\]
Then
\begin{equation}\label{ratios}
 \begin{aligned}
 U_i(q)&=\frac{x R_i}{C_i(q)}
       =\frac{1+y/2}{V_y^2(1+(E_i^c+Dy)/P_i)F_i^c},\\
 V_i(q)&=\frac{x J_i}{C_i(q)}
       =\frac{1-2h_b^2/B}{V_y^2(1+(E_i^c+2Dy)/P_i)F_i^c}.
 \end{aligned}
\end{equation}
In evaluating $F_i^c$ use the differences
$T_q-T=-(q-d)(q+d)/(T_q+T)$ and
$z_q-z=2r(q-d)(zz_q)^2/(z_q+z)$.

Set $q=d_N$ and $m_0=|C_M(q)C_N(q)/(C_M(q)-C_N(q))|$. The shared linear term in the means cancels in \eqref{nominal}, giving
\begin{equation}\label{deltad}
 |\ddh-d|\le
 \frac{m_0}{x}\left(|k|\,|U_M-U_N|
 +\sum_i\frac{|U_i|\,|\nu_i|}{r_i^2s}\right)
 +\max_i|\delta_i^d|+10^{-8}.
\end{equation}
We may intersect this bound with the larger individual bound because the two nominal mean weights are convex. Call the resulting upper bound $\delta_d$. Now take $q=\ddh$ in \eqref{ratios} to get $J_i=c_iV_i(\ddh)/x$.

\subsection{Controlling the component outside the correction space}
Let $\mathcal L=\spann(v,m,n)$, with $m,n$ from \eqref{frame}. If $j_0=0$, add any unit $n\perp v,m$ for the proof only. Both $M,N$ belong to $\mathcal L$. For any vector $z$ let $z_o=\norm{\Pi_{\mathcal L^\perp}z}$. Set
\[
 \Omega=J_M-J_N,\qquad
 \zeta=(J_M\zeta_M-J_N\zeta_N)/\Omega .
\]
For analysis consider $(J_MN-J_NM)/\Omega$. It cancels $\gamma b$ exactly. Write it as $\pr{v}(Xu+Ye+Zb)+\delta$ with $\norm\delta\le E$ by combining \eqref{twoH} with the same convex weights. The main part of $Y$ is $J_MJ_N(\zeta_N-\zeta_M)k/(s\Omega)$.

\begin{lemma}[Projection estimate]\label{projection}
If the combination above is in $\mathcal L$ and
\[
 L=X-\frac{|Y|dx+|Z|d|\beta|/T}{T}>0,
\]
then
\[
 u_o\le U_o=\frac{|Y|c_x+|Z|+E}{L},\qquad
 e_o\le c_x+dx U_o/T .
\]
\end{lemma}
\begin{proof}
Write $w_*=\pr v u/T$. We have $e^\top w_*=dx$, $b^\top w_*=-d\beta/T$. In the orthogonal complement of $v,w_*$ the length of the projection of $e$ is $c_x$ and that of $b$ is at most one. The coefficient of the principal vector along $w_*$ is at least $LT$, and its remaining part has length at most $|Y|c_x+|Z|$. Projection to $\mathcal L^\perp$ annihilates the entire combination. Since $\norm{\Pi_{\mathcal L^\perp}w_*}=u_o/T$, the two inequalities follow.
\end{proof}

For $\norm{J_d}<.18$ apply the same lemma to $(c_MN-c_NM)/\omhat$ in $\spann(v,m)$ to bound $|u^\top n|$. In this application $Z$ still contains
\[
 \frac{\gamma c_M c_N}{x\omhat}\big(V_N(\ddh)-V_M(\ddh)\big).
\]
The implementation in \code{stage.hpp} retains this difference. The exact combination was used only to control the unobserved component.

\subsection{The large-difference case and the orientation}
Subtracting \eqref{twoH} gives
\begin{equation}\label{Jd}
 J_d=\pr v\{\Delta X u+(\Omega\zeta k/s+\Delta Y)e+
               (\Omega\gamma+\Delta Z)b\}+\delta_J .
\end{equation}
Let $E_X,E_Y,E_Z,E_J$ bound $|\Delta X|,|\Delta Y|,|\Delta Z|,\norm{\delta_J}$, respectively. The second and third differences use only $Y_i^e,Z_i^e$. Then
\begin{equation}\label{Jbounds}
 \begin{aligned}
 |u^\top J_d|&\le E_X T^2+\Omega |k|d|\zeta-1|+
       d(sE_Y+|\beta|E_Z)+TE_J,\\
 \norm{J_d}&\ge\Omega\gamma\sqrt{1-\beta^2/T^2}
      -(\Omega|\zeta k|/s+E_Y)c_x-E_Z-E_J .
 \end{aligned}
\end{equation}
The first line uses the cancellation between the two axes, the second the projection perpendicular to $v,u$. In the large-difference case $n=J_d/\norm{J_d}$. Divide the first bound by the larger of $.18$ and the lower bound in the second line. Write $U_n$ for the bound on $|u^\top n|$ in either case.

The interval checks require $U_o,U_n<T/2$. The small-difference combination has positive inner product with $w_*$ because $LT-E>0$ for that combination. In the large-difference case the exact combination projected onto $J_d^\perp$ is precisely $\pr{J_d}N$. Its inner product with $w_*$ is at least
\[
 (1-U_n^2/T^2)(LT-E)-(U_n/T)LU_o>0 .
\]
Indeed $E\le LU_o$, so the bound exceeds $LT(3/8-1/4)$. Consequently the normalizations are well defined and $u^\top m$ takes the positive root. Set $U_m=\sqrt{T^2-U_o^2-U_n^2}$. By $u^\top m\ge U_m$ and the derivative of $\arcsin$,
\begin{equation}\label{Dh}
 \begin{aligned}
 |u^\top h|&\le D_h=\frac{\delta_d}{\min(T,\widehat t)}
             +\frac{\ddh(U_n^2+U_o^2)}{T+U_m},\\
 u^\top a&\ge D_a=\sqrt{1-D_h^2-U_o^2-U_n^2},\qquad
 1-u^\top a\le\frac{D_h^2+U_o^2+U_n^2}{1+D_a}.
 \end{aligned}
\end{equation}
Here $u^\top a=\ddh d+\widehat t\,u^\top m>0$.

\subsection{Signed gain for the scalar corrections}
Project \eqref{Jd} onto $\mathcal L^\perp$. Then
\[
 \gamma b_o\le (E_X U_o+E_Y e_o+E_Z+E_J)/\Omega+|\zeta k|e_o/s .
\]
Only divide by $\gamma$ with a positive lower bound, using $b_o\le1$ otherwise. Orthogonality $b^\top u=0$ gives
\[
 |b^\top m|\le B_m=\frac{d|\beta|+U_n+b_o U_o}{U_m},\qquad
 |b^\top n|\ge B_n=\sqrt{(1-\beta^2-B_m^2-b_o^2)_+}.
\]
Use $e_n,e_a$ for upper bounds on $|e^\top n|,|e^\top a|$. We can take
\[
 e_n\le\min(\sqrt{1-B_n^2},c_x+dx U_n/T),\qquad
 e_a\le(D_h+U_n e_n+U_o e_o)/D_a .
\]
The relation $v=\ddh a-\widehat t h$ gives $e^\top h=(s+\ddh e^\top a)/\widehat t$. Enclose this ratio using the difference formula for $\widehat t-T$.

Write $K_a,K_h$ for bounds on $|\gamma b^\top a|,|\gamma b^\top h|$. Start with the rotation in \eqref{frame} and $\gamma B_m$. If $m\perp J_d$, intersect the bound for $\gamma|b^\top m|$ with
\[
 (E_X T+E_Y+E_Z+E_J)/\Omega+|\zeta k|/s .
\]
Further intersect the bounds using
\[
 K_h\le(\ddh K_a+|k|)/\widehat t,\qquad
 K_a\le(D_hK_h+\gamma U_n+\gamma b_o U_o)/D_a .
\]
These inequalities describe updates to the respective upper bounds.

Finally, put $r_0=\omhat/\Omega$, $g_n=\gamma b^\top n$. Since $J_d^\top n=\norm{j_0}$,
\begin{equation}\label{gz}
 |g_n-r_0\gh|\le j_z=
 (E_X U_n+E_Y e_n+E_Z+E_J)/\Omega+|\zeta k|e_n/s .
\end{equation}
Hence $\gh\in[(\gamma B_n-j_z)_+,\gamma+j_z]/r_0$. To use $n$ in a correction we require a positive gain. Either $\gamma B_n>j_z$ or $r_0\gh>j_z$ implies $g_n>0$. In the first case a nonpositive sign would contradict \eqref{gz} and $|g_n|\ge\gamma B_n$. Every retained correction branch verifies a sufficient condition before division.

\section{Correction in a fixed space of dimension at most three}\label{corrections}
\subsection{Exact response to one opposite pair}
For $x=h+La+z_0 n$ put $X=e^\top x$, $H=b^\top x$, $K=\gamma H$, $d_x=u^\top x$. On each side use $w_0=\pm r$, $w=w_0x$, $t=w_0X$, $h_b=w_0H$. Write $D_*,c_*$ for that side's nominal quantities in \eqref{pairs} and $z_*=D_*^{-1/2}$. By \eqref{Dh},
\[
 |D-D_*|\le2r(D_h+|L|(1-D_a)+|z_0|U_n).
\]
The interval checks verify $A_L>0$, $A_L^2-4DC_L>0$, $y>-.1$ and $X>.6$ at the probes used here. For the larger shifted root, substituting \eqref{quad} into \eqref{pairs} yields
\begin{equation}\label{Yresponse}
 \begin{aligned}
 Y&=d_x+c_* R_*\left(K+\frac{\nu}{r^2 X}\right)+\delta_Y,
 &|\delta_Y|&\le\eta/(r(G-\eta)^3),\\
 R_*&=\frac{D}{X D_*}\frac{1+y/2}{1+y}\frac1{1+\delta_*},\\
 \delta_*&=\frac{(h_b/t)^2+(\ell_c z_*-\ell z/X)/w_0
                     +(\eps+D y-\nu)/t^2}{1-\ell_c z_*/w_0}.
 \end{aligned}
\end{equation}
Indeed $Y-d_x$ without reading error is $-Dy(1+y/2)/(w_0(1+y)^2)$, and $(A_L+Dy)(1+y)=L_0+\eps+Dy-\nu$. Use $z-z_*=(D_*-D)(zz_*)^2/(z+z_*)$ when comparing the two reciprocal square roots.

Denote the two responses by $R_\pm$ and put
\[
 e_\pm=R_\pm\frac{|\nu_\pm|}{r^2X}+
           \frac{|\delta_{Y,\pm}|}{|c_\pm|}+10^{-11},\qquad
 \theta=\frac{c_+}{c_+-c_-}.
\]
We have $c_+>0>c_-$. With $\bar R=\theta R_++(1-\theta)R_-$ and $\bar e$ defined by the same convex weights, the two estimates in \eqref{pairs} satisfy
\begin{equation}\label{pairerror}
 \begin{aligned}
 |\widehat K-\bar R K|&\le\bar e,\\
 |\widehat D_x-d_x|&\le
 \frac{-c_+c_-}{c_+-c_-}
 \big(|R_+-R_-|\,|K|+e_++e_-\big).
 \end{aligned}
\end{equation}

\subsection{Sharpening the determinant error}
Bounding all terms in $\nu$ separately overcounts the same row perturbation. Let $v_1^\top,v_2^\top$ be the two rows of $\delta W$ and $f_{*1}=\ell z-t-\gamma h_b$. The terms linear in $\delta W,\BP$ in \eqref{quad} are
\[
 v_2^\top[-\gamma(D e+tQ)+f_{*1}(t b-h_b e)]
 +v_1^\top h_b(t b-h_b e)
 +\Xg^\top\adj(\jj)f_* .
\]
Here $Q^\top e=-t$, $Q^\top b=-h_b$, so the component of the first bracket along $b$ is exactly $t(\ell z-t)$. Define
\[
 R_2^2=[\gamma(D-t^2)+h_b f_{*1}]^2+t^2(\ell z-t)^2
       +\gamma^2t^2(D-1+4/D-t^2-h_b^2).
\]
The last term bounds the squared norm in the orthogonal complement, since $\norm Q^2\le D-1+4/D$ for all $u^\top p$. Consequently
\begin{equation}\label{nustar}
 |\nu|\le\sigma\big(R_2+|h_b|\sqrt{t^2+h_b^2}
              +2\norm w\,\gamma|h_b|+.0004\big).
\end{equation}
To check the remainder, $\norm{\delta C-\delta WU}\le2\sigma^2$. With $q=\sqrt{t^2+h_b^2}$ the terms of order two and higher are bounded by
\[
 \begin{aligned}
 &D(2\gamma\sigma^2+\chi_c^2)
 +q(2\sigma^2\norm{f_*}+\chi_c\sigma\norm Q)\\
 &\hspace{1.8em}{}+2\sigma\norm w(\gamma\sigma\norm Q+\chi_c\norm{f_w}).
 \end{aligned}
\]
Use $D\le26$, $q\le4$, $\norm Q\le5.1$, $\norm{f_*},\norm{f_w}\le7.6$ to get less than $.0004\sigma$. The verifier takes the smaller of \eqref{nustar} and $\mathcal V_0$ in \eqref{EV}. Averaging independent errors would be unjustified for this shared perturbation.

\subsection{Iteration and clipping}
On a correction branch $g_n>0$. Let $g_d$ be $\gh$ or $\max(\gh,70\sigma)$ as specified in \secref{procedure}, and $r_g=g_n/g_d$. Then \eqref{gz} gives
\[
 r_g\in\frac{[\gamma B_n,\gamma]}{g_d}\ \cap\
 \left(r_0+\frac{[-j_z,j_z]}{\gh}\right)\frac{\gh}{g_d}.
\]
For the floored denominator the final factor is $\min(1,\gh/(70\sigma))$. Keeping the frame fixed makes $K(z_0)=K(0)+g_nz_0$ affine. Initially $|K(0)|\le K_h+|L|K_a$. Recompute \eqref{Yresponse}--\eqref{pairerror} for every update and use
\begin{equation}\label{contract}
 |K_{\rm new}|\le |1-r_g\bar R|\,|K|+r_g\bar e+10^{-11}.
\end{equation}
If the update is clipped, take the maximum with $(K_h-.16g_n)_+$. For $L=0$ the projection cannot move away from a root inside the clipping interval. For a root outside, the nearer endpoint supplies the additional bound whenever projection increases the error. For the next input use
\[
 |z_0|\le\frac{K_h+|L|K_a+|K_{\rm new}|}{g_n},\quad
 X\in e^\top h\pm(|L|e_a+|z_0|e_n),\quad |H|\le |K|_{\max}/\gamma .
\]
When clipping is certain also use $|z_0|\le.16$. This avoids accumulating the lengths of past displacements. Each probed $r\norm x$ is checked to be below 3.99.

If the two final residuals at $L=\pm\lambda_c$ are at most $K_*$, adding and subtracting gives
\[
 |\gamma b^\top(a+y_a n)|\le K_*/\lambda_c,\qquad
 |\gamma b^\top(h+y_h n)|\le K_* .
\]
When only $h$ is corrected the first bound stays $K_a$, and with no correction both bounds stay unchanged. Call the two bounds $k_a,k_h$. Then $|y_a|\le(K_a+k_a)/g_n$, $|y_h|\le(K_h+k_h)/g_n$ for corrected components. Use zero directly for each uncorrected component.

\subsection{Orthonormalization and the angular pair}
Let $A_y,B_y$ bound $|y_a|,|y_h|$. The remaining unit normal in $\mathcal L$ is $n'=\Nrm(n-y_a a-y_h h)$. The second vector has length at least one after subtracting its projection on $a'$, since its squared length becomes $1+y_h^2/(1+y_a^2)$. Thus
\[
 \begin{aligned}
 k_A&=k_a,& k_H&=k_h+A_yB_y k_a,\\
 D_H&=D_h+B_y U_n+A_yB_y,& E_A&=e_a+A_y e_n
 \end{aligned}
\]
bound $|\gamma b^\top a'|$, $|\gamma b^\top h'|$, $|u^\top h'|$, $|e^\top a'|$, respectively. Initially take $U_N=U_n+A_y+B_yD_h$ and $E_N=e_n+A_y e_a+B_y$ to bound the two normal projections $|u^\top n'|$, $|e^\top n'|$. If a correction was made, put
\[
 B_N=\sqrt{\big(1-b_o^2-(k_A/\gamma)^2-(k_H/\gamma)^2\big)_+}.
\]
For $B_N>0$, orthogonality of $b$ to $u,e$ allows intersecting the bounds for $U_N,E_N$ with
\[
 \frac{(k_A+D_H k_H)/\gamma+U_o b_o}{B_N},\qquad
 \min\left(\sqrt{1-B_N^2},\frac{(k_H+E_A k_A)/\gamma+e_o b_o}{B_N}\right),
\]
respectively. The checks verify $u^\top a',e^\top h'>0$ before using positive roots. In particular
\[
 e^\top h'\ge\max\left\{\sqrt{(1-E_A^2-e_o^2-E_N^2)_+},
 \frac{e^\top h-B_y e_n-A_yB_y}{\sqrt{1+B_y^2}}\right\}.
\]

For the last pair ($r=2.1$, $L=z_0=0$) let $\delta_{\rm ang}$ be the second bound of \eqref{pairerror}. Use $X=e^\top h'$ and $|H|\le\sqrt{1-X^2}$, also $|H|\le k_H/\gamma$ if $\gamma>0$. Hence $|d_*|\le d_b=D_H+\delta_{\rm ang}$. With $u^\top a'\ge D_A=\sqrt{1-D_H^2-U_N^2-U_o^2}$, the strict inequality $D_A>d_bD_H$ ensures positive orientation in \eqref{finalrot}. We obtain
\begin{equation}\label{finalbounds}
 \begin{aligned}
 |u^\top h_f|&\le d_f=\delta_{\rm ang}+d_b(1-D_A),\\
 Q_f&=d_f^2+U_N^2+U_o^2,\qquad
 \norm{a_f-u}\le E_f=\sqrt{\frac{2Q_f}{1+\sqrt{1-Q_f}}},\\
 |\gamma b^\top a_f|&\le k_A+d_b k_H,\qquad
 |\gamma b^\top h_f|\le k_H+d_b k_A,\\
 e^\top h_f&\ge\max\left\{\frac{e^\top h'-d_b E_A}{\sqrt{1+d_b^2}},
             \sqrt{(1-E_f^2-E_N^2-e_o^2)_+}\right\}.
 \end{aligned}
\end{equation}
The first term of the last maximum is positive on all retained boxes. The second uses $e^\top u=0$.

\section{A finite cover of all promised sources}\label{finish}
The correction space $\mathcal L$ has dimension at most three. The interval calculation covers \emph{four} continuous parameters $(s,\gamma,\omega,\ell)$. The cap gives $T=s\sqrt{1+\omega^2}\le.96$ and $d=\sqrt{1-T^2}$. Intersect $|\beta|\le s\omega$ with the bounds of \secref{finalcap}, using $|k|_{\max}/\gamma$ only on boxes with positive lower endpoint for $\gamma$. The unobserved directions, the fixed operator perturbation and all allowed errors are enclosed by the preceding norm bounds. No grid of trial orientations is needed.

\subsection{Starting boxes and branch coverage}
Every group uses $1\le\ell\le1.08$ and $0\le\omega\le\omega_{\max}$. The seven weak groups are as follows. A dash means no extra restriction beyond those already specified.
\[
\begin{array}{lcccc}
\toprule
 \text{Case}&s&\gamma&\omega_{\max}&\text{Extra upper bound on }|\beta|/s\\
\midrule
 \text{Ordinary}&[.29,.4]&[0,.0002]&.125&\text{--}\\
 \text{Ordinary}&[.233,.475]&[.0002,.003]&.302&.16\\
 \text{Ordinary}&[.475,.96]&[.0002,.003]&.223&.16\\
 \text{Ordinary}&[.233,.96]&[.003,.08]&.302&\text{--}\\
 \text{Exceptional}&[.765,.96]&[.0002,.003]&.15&.14\\
 \text{Exceptional}&[.765,.96]&[.003,.006]&.23&.14\\
 \text{Exceptional}&[.765,.96]&[.006,.02]&.23&\text{--}\\
\bottomrule
\end{array}
\]
The second row covers $s=.475$ with the full $.302$ bound. Starting the third closed box there imposes no sharper estimate on that boundary. Each of the two strong step pairs uses $s\in[.233,.96]$, $\omega_{\max}=.302$ and five closed shear intervals with endpoints $.003,.02,.08,.25,.6,1$. Exceptional endpoints always use the weak setting. Together the groups cover all stage inputs established in \secref{arc}.

The primary computation \code{global.cpp} bisects closed boxes. Its tests first remove geometric impossibilities, then evaluate the frame and the step flag. On the remaining boxes they test each possible choice in \eqref{frame} and each correction branch, including overlaps from $g_*$. If a needed estimate is inconclusive, the computation subdivides and requires success on both children. Arithmetic overflow guards trigger subdivision or failure. No undecided box counts as a successful proof.

\begin{checkpt}[Final bounds on the source family]\label{sourcecert}
The 17 groups visit 15,335 nodes to depth at most 27. Thus $(15\,335+17)/2=7\,676$ terminals consist of 7 geometric exclusions, 207 step exclusions and 7,462 retained boxes. With overlapping decisions, 7,907 cases remain, comprising 249 without correction, 1,420 correcting $h$ alone and 6,238 using both signs of $L$.

A second check rebuilds all closed boxes from the first subdivision and evaluates exclusions and retained cases with outward integer intervals at scale $10^{25}$. The table gives the resulting conservative bounds before the final coordinate rounding. The last row is a lower bound.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Quantity&Primary bound&Second enclosure&Required in \eqref{I}\\
\midrule
$\norm{a_f-u}$&$.00770$&$.007690762019$&$.008$\\
$|u^\top h_f|/\sigma$&$5.61$&$5.602340$&$13$\\
$|\gamma b^\top a_f|/\sigma$&$11.972$&$11.971371$&$12$\\
$|\gamma b^\top h_f|/\sigma$&$7.9999$&$7.999853$&$8$\\
$e^\top h_f$&$.94782$&$.9478286687$&$.947$\\
\bottomrule
\end{tabular}
\end{center}
\end{checkpt}
The tightest bound, before decimal shortening, is $79\,998\,525\,939\,347\,739\,737/10^{25}$ on $|\gamma b^\top h_f|$. The remaining distance to $8\sigma$ exceeds $1.474\td{-10}$. The primary acceptance comparisons reserve $10^{-10}$ internally. The exact integer orthogonalization changes the vectors by less than $10^{-23}$.

\begin{proof}[Proof of Theorem~\ref{thprop}]
Lemma~\ref{pilotle} gives a nonzero initial vector and the covered cap. Sections~\ref{turn} and~\ref{arc} justify the steering choices, including the skipped branch, measured secant and possible unmeasured endpoint. Sections~\ref{frameproof} and~\ref{corrections} propagate the bounds through the actual simplex and correction decisions. Certificate~\ref{sourcecert} proves \eqref{I} with room for the rounding of \secref{arith}. All reciprocal and normalization steps used on the selected branches are defined. The largest simplex norm is bounded by $\sqrt{3.9^2+(.000320)^2}$, the correction probes are below 3.99, and all other proposal labels have norm at most 3.9 before rounding. The refinement argument of \secref{arith} therefore applies within the 471 calls in Table~\ref{budget}. Proposition~\ref{acceptance} proves guaranteed acceptance for every admissible continuation.
\end{proof}

\section{Executable verification and numerical diagnostics}\label{evidence}
\subsection{Proof computations}
The supplementary archive contains the fixed band table, exclusion trees, source verifiers, a decoder, raw query records and a separate set of checks. The entry point is \code{reproduce.py}. The primary source and posterior verifications need no eigensolver. In a fresh extraction, the following commands run the two proof paths and the additional checks.
\begin{quote}\small\ttfamily
python3 -I -B reproduce.py check\\
python3 -I -B reproduce.py posterior\\
python3 -I -B reproduce.py bounds\\
python3 -I -B reproduce.py independent
\end{quote}
The option \code{all} also runs the record reconstruction, rejection tests, conditional cases and floating-point diagnostics. The switch \code{-{}-compare} additionally requires byte equality with the supplied reference logs. The English guide gives dependencies, source locations and the exact radius interface. For a shorter demonstration, \code{python3 -I -B example.py upper} replays a 499-reading record and repeats its last 28 label calculations from the proposed frame alone.

The primary interval programs in \code{continuous.py} compile as C++20 with assertions and signed-overflow trapping. Endpoints are signed integers in units of $10^{-14}$, with signed 128-bit products. Division rounds outwards. An approximate square-root seed is corrected by integer square comparisons. Floating-point heuristics can select the next subdivision axis. Acceptance is determined by integer comparisons. Rational checks in \code{scalars.py} cover scalar estimates preceding the continuous verification. A separate integer verifier checks the saved posterior trees. The search program that found the weights is unnecessary for validation.

\begin{table}[ht]
\centering\small
\caption{Dependencies of the second verification. The second checks share data and, where indicated, formulas or a partition with the primary checks.}\label{dependencies}
\begin{tabularx}{\linewidth}{@{}lX@{}}
\toprule
Program & Input and scope\\
\midrule
\code{smallpilot.py}&Recomputes \eqref{weights} on a separate subdivision, using the derived scalar envelopes.\\
\code{arc\_check.py}&Rebuilds interval arithmetic and arc checks, retaining reviewed differentiation and frame formulas from the source headers.\\
\code{calibration\_check.py}&Takes subdivision and terminal types from the primary run, reconstructs boxes and recomputes the inequalities.\\
\code{independent\_bands.py}&Encloses the polygon in \eqref{strip} and \eqref{bins} and compares it with the frozen table.\\
\code{independent\_tree.py}&Reads the table and trees, reconstructs the constraints and checks degree-seven expansions.\\
\code{independent\_records.py}&Checks the fixed jets, algebraic endpoints, outputs and terminal labels from the data.\\
\code{check\_retries.py}&Exercises the decoder with forced interval refinement and a baseline input.\\
\bottomrule
\end{tabularx}
\end{table}
All checks listed in Table~\ref{dependencies} were rerun from the frozen inputs. The proof combines analytic inequalities with exhaustive interval enclosures. It has not been formalized in a proof assistant. The 148,477 leaves and the continuous subdivisions count offline work. The observations needed for the online test are precisely the 28 scalar readings in \eqref{test}.

\given{Identifying the proof inputs}
The file \code{inputs/source.zip} contains 39 payloads and an inner checksum index. Its SHA-256 digest is
\begin{center}
\small\ttfamily 8967f6b776cf014808d4105f4200be583d43ab23839beef477ab35f5ad567767
\end{center}
The outer manifest covers the article source and both sets of checks. A fresh run verifies the fixed input digest and all entries of the inner index before extracting a working copy.

\Needspace{.31\textheight}
\subsection{Realization at one position}
For the examples use zero-based coordinates with $p$ the first basis vector (index 0), $\xi_1=1/2$, $\xi_{160}=\sqrt3/2$, and all other coordinates zero. The component of index 160 belongs to the nineteenth added $V$ block, so the orbit is free. Put $x=J_{20}^\top\xi$ and $L_x=(I-xx^\top)^{-1}J_{20}^\top$. On a small neighbourhood of $\xi$ define
\[
 f(\zeta)=\Nrm\big(u+A L_x(\zeta-\xi)\big).
\]
Tangency gives a denominator at least one and $L_x(I-\xi\xi^\top)J_{20}=I$. Differentiation recovers \eqref{jet}. The five translated neighbourhoods can be disjoint. Taper the linear term to zero on an inner annulus with a flat cut-off. On an outer annulus join the constant $u$ to $p$ along a smooth spherical path flat at its ends. Translate by the group action on the other four neighbourhoods. Shrinking first the linear term and then the path gives an equivariant null-homotopy. These examples carry no information about a nonzero topological generator.

For the common two-ball baseline one uses stereographic coordinates from the pole $J_{20}p$, with unit support balls centred at $\pm2$ times an orthogonal trivial axis. At the selected point the stereographic norm is one and the absolute projection onto that axis is at most $1/2$. Thus both distances to the centres are at least $\sqrt3$. The baseline equals $p$ on a sufficiently small neighbourhood and the first write there is $((1-\chi)p,\psi(y))$. The second is $(\chi f,0)$. This places the local jets in the original pulse system \eqref{pulses}.

\subsection{Exact replay of the radius interface}
The 14 fixed jets of Table~\ref{runs}, defined in \code{records.py}, include both signs of $\tau$ and of the shear, zero shear, oblique axes, rotating ranges and perturbations attaining the operator bound. The callback receives an 88-tuple of integers in units of $10^{-26}$. Only one reported radius returns to the decoder, as an integer in units of $10^{-10}$ or a rational number in physical units. No root classification is returned. The integer records use upward, downward, alternating and history-dependent rounding.

For each rational jet and issued label, $T,H$ in \eqref{TH} lie in $\mathbb Q(\sqrt D)$. The primary code compares rational squares to resolve the exact sign of the discriminant and uses integer square roots to enclose the radius. A second method tests a proposed endpoint $t>1$ using $g=(t-1)^2/t$. For real roots the radius exceeds $t$ if $T>2g$, and otherwise the sign of $gT-g^2-H$ decides the comparison. For conjugate roots put $J_*=g(g+4)-T$. If $J_*<0$ the radius exceeds $t$. Otherwise use the sign of $(g+2)^2H-J_*^2$. These comparisons follow from Lemma~\ref{common} and preserve equality at a repeated root.

\begin{table}[ht]
\centering\small
\caption{Complete replays. The error column rounds the upper bound on $10^6\norm{a-u}$ upwards. The last column counts separate full-matrix double-precision discrepancies greater than $10^{-10}$.}\label{runs}
\begin{tabular*}{.98\linewidth}{@{\extracolsep{\fill}}llrrr@{}}
\toprule
Record & Feature & Probes & Error & Exceedances\\
\midrule
\code{jordan} & 172 repeated-root labels &482&89&0\\
\code{destroyed} & $\Delta A=\sigma b_0e_0^\top$ &499&156&0\\
\code{semisimple} & Zero shear, negative $\tau$ &474&21&0\\
\code{zero\_range} & Zero shear, rotated range &474&5&0\\
\code{tiny} & Shear $.0001$ &482&24&0\\
\code{mild} & Shear $.001$, rotated range &482&85&169\\
\code{long\_arc} & Arc endpoint parameter $1$ &498&2&1\\
\code{middle} & Second step $150\sigma$ &499&282&0\\
\code{upper} & Oblique axes, shear $1$ &499&235&171\\
\code{reverse} & Both signs negative &499&594&0\\
\code{oblique\_full} & Dense axes, $u\perp p$ &499&347&10\\
\code{mixed\_full} & Dense rotation, negative $\tau$ &499&325&12\\
\code{tilted\_full} & Dense projections, full perturbation &499&745&0\\
\code{edge} & Shear $.0039$ &482&5&4\\
\midrule
Total &&6,867&&367\\
\bottomrule
\end{tabular*}
\end{table}

The algebraic endpoint checks certify all 6,867 enclosures of width $10^{-34}$. The largest reading error is below $9.994\td{-11}$. There are 4,972 pairs of distinct real roots, 1,226 repeated roots and 669 conjugate pairs. All 392 terminal labels and accepted bins agree upon replay. The largest issued norm is below 3.981134. Two forced retries on each of \code{upper} and \code{jordan} reach 420 working places with no extra probes. Baseline records, rows lacking a common bin, a final reading changed to baseline, an invalid row identifier, a negative weight and a zero contradiction margin all trigger rejection in the relevant checks.

\Needspace{.21\textheight}
\subsection{Conditional tests and the limit of double precision}
Two further tests start from a prescribed intermediate direction
\[
 c_0=\sqrt{1-s^2-\beta^2}\,u-se+\beta b,\qquad
 u=p,\quad \ell=1,\quad \Delta A=0,\quad s=1/3 .
\]
Each starting point lies in its proved cap. For $\gamma=1,\beta=-.055$ the next 323 readings include 88 conjugate-root probes at $r=.15$. For $\gamma=.001,\beta=.035$ the 322 subsequent readings reach the endpoint without a measured reversal and with $\gamma\beta_T>73\sigma$. Both tests pass. They exercise suffixes only. We do not assert that the first 176 probes generate these prescribed directions.

For comparison \code{physical.py} assembles a full $262\times262$ derivative at every recorded label. In double precision 367 radii differ from the midpoints of the algebraic enclosures by more than $10^{-10}$. The largest discrepancy is approximately $3.665614\td{-8}$ at zero-based label 6 of \code{upper}. The certified readings come from algebraic enclosures. The separate eigensolver calculation demonstrates the risk of using unvalidated floating-point values for this error budget.

At five labels per case the code also checks every column by real centred differences with step $10^{-5}$. It evaluates the actual flat radial cut-off, applies the two opposite pulse displacements separately, and uses gates constant within $10^{-3}$ of the clock plateaux. The largest entrywise discrepancy across 70 matrices is about $2.683043\td{-10}$. This measures derivative agreement. The pulse updates were integrated analytically in \eqref{return}. The replay is a numerical experiment with that map, without an independent time integration of the continuous pulses or laboratory measurements.

\clearpage
\section{Scope of the conclusion}
The inference concerns one exact position, one fixed jet and the indicated initial memories. The source-independent guarantee is the implication of the 28-probe test for any accepted orthonormal pair. Guaranteed production of such a pair uses \eqref{source}. The proof does not establish optimality of 499 or a short decoder for a general unknown 88-dimensional derivative. It determines neither a whole angular layer nor an extension obstruction. The conclusions concern only the system and hypotheses stated here. They do not extend to periodic-orbit Floquet data or a five-channel system.

\section*{Authorship, computational assistance and rights}
\phantomsection\addcontentsline{toc}{section}{Authorship, computational assistance and rights}
Rui Hao proposed the broader research problem and set the direction of the project. He approved this manuscript for public release. He has checked and understood parts of the work but has not personally verified all the mathematical arguments.

Generative AI agents contributed substantially to the mathematical arguments, the adaptive procedure and the certificate search. They wrote verification software, conducted numerical experiments, performed a separate internal check, consulted the cited literature, and prepared the English text and typesetting. Table~\ref{dependencies} identifies shared inputs and reused formulas. These checks do not constitute independent human verification or external peer review.

\begingroup\hyphenpenalty=10000\exhyphenpenalty=10000
\noindent\textbf{Rights notice.}\enspace
No permission is granted to use this manuscript or supplementary materials for training or fine-tuning AI models without the rights holder’s express written consent.
\par\endgroup
The author has selected \href{https://hexagonmath.org/licenses/nonexclusive-distrib-no-ai-training/1.0/}{HEX NOAI 1.0} for distribution of the article through Hexagon. The accompanying rights statement covers the supplementary materials.

\end{document}